\documentclass[12pt,a4paper]{article}
\usepackage[margin=30mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,tabularx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{22,53,88}
\definecolor{sea}{RGB}{0,96,94}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\allowdisplaybreaks[2]
\newcommand{\SegC}{\Sigma^{\mathrm{ord}}}
\newcommand{\VerC}{\Sigma^{\mathrm{sym}}}
\title{\bfseries\color{ink}Universal Affine Sections and\\Unique Minimal Spanning Schemes\\for Cubic Border Rank}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={Universal Affine Sections and Unique Minimal Spanning Schemes for Cubic Border Rank},pdfsubject={Secant varieties, cubic forms and finite spanning schemes}}
\begin{document}
\maketitle
\begin{abstract}
Every affine scheme of finite type over the complex numbers is an affine-linear section of a secant cone of a cubic Veronese variety. The same family and the same threshold give exactly the same scheme in the ordinary three-factor Segre problem. Both intersections recover the defining ideal, including nilpotents. At every complex point of the family the two border ranks agree and the shortest finite spanning scheme is unique even with independent tensor factors. It lies on the diagonal and is nonreduced, so both actual ranks are strictly larger.

At the first threshold the two functors of finite locally free embedded spanning schemes are represented by the given affine scheme itself. The abstract finite scheme can be kept constant over that entire base. The cubics are concise and their normal hypersurfaces share a smooth hyperplane section. They can be made smooth at any prescribed finite set of parameters. Distinct parameters remain inequivalent under independent projective coordinate changes in all three slots, even over nonreduced bases. Every shortest marked degeneration with coefficient poles of order at most two after normalization recovers the same embedded scheme in its flat limit. Higher symmetric thresholds realize consecutive powers of the defining ideal. We construct the family by adjoining four cubes per basis vector to a tensor defined by a Frobenius algebra and recovering the finite scheme from an exterior flattening.
\end{abstract}
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Question & Main result\\
\midrule
Which affine sections occur? & Theorem~\ref{in:main}\\
What forces the unique witness? & Theorem~\ref{ri:rigid}\\
What do the equations recover? & Theorem~\ref{eq:main}\\
How do later thresholds behave? & Theorem~\ref{ap:flag}\\
\bottomrule
\end{tabular}
\end{center}
\newpage
\tableofcontents

\section{Four realizations of one affine scheme}\label{in:first}

A cubic tensor gives two different questions about sums. One can approximate it by cubes of linear forms, or one can allow each summand to use three independent linear forms, one in each slot. The second problem admits more decompositions. A further question asks for a finite scheme whose linear span contains the tensor. In that problem a collision of summands can be recorded by a nonreduced scheme. Even when the minimum lengths agree, there is no reason from the definitions for the minimizing schemes to be unique.

Consider an arbitrary list of polynomials
\[
 f_1(t),\ldots,f_a(t)\in P=\mathbb C[t_1,\ldots,t_q].
\]
We construct a cubic varying affinely with $t$. One integer $R$ suffices to ask all of the following questions.
\begin{enumerate}[leftmargin=2em]
\item Does the cubic belong to the cone of limits of sums of $R$ cubes?
\item Does the tensor belong to the cone of limits of sums of $R$ products with independent slots?
\item Is there a length-$R$ finite scheme spanning it in the cubic Veronese embedding?
\item Is there such a scheme in the three-factor Segre embedding?
\end{enumerate}
The answer in every case is the scheme cut out by $f_1,\ldots,f_a$. For the last two questions the witness itself is part of the answer. Even over a parameter ring with nilpotents there is exactly one such embedded family if the equations hold, and none otherwise.

Compare the equations $t=0$ and $t^2=0$. Both have the same complex solutions. Over $\mathbb C[\epsilon]/(\epsilon^2)$ the parameter $t=\epsilon$ solves the second and fails the first. Our constructions distinguish these parameters by pulling back ordinary secant equations. They also distinguish them by the existence of an embedded family of finite schemes. In the second construction the nilpotent parameter admits no additional choices of the witness. This last assertion would not follow from uniqueness on complex points.

\subsection{The main theorem}

Use $\mathbb P(V)$ for the space of lines in $V$. The cones
\[
 \VerC_R(V)\subseteq \operatorname{Sym}^3 V,\qquad
 \SegC_R(V)\subseteq V^{\otimes3}
\]
are the reduced Zariski closures of sums of $R$ cubes and sums of $R$ simple tensors, respectively. We identify symmetric tensors with a linear subspace of the tensor product. The rank threshold uses $R$ summands, so the projective linear spaces spanned by $R$ independent points have dimension $R-1$.

\begin{theorem}[Simultaneous cubic sections]\label{in:main}
Let $X\subseteq\mathbb A^q_{\mathbb C}$ be any closed subscheme. There exist a vector space $V$, an affine-linear closed embedding
\[
 F\colon\mathbb A^q\longrightarrow\operatorname{Sym}^3 V
\]
and a positive integer $R$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item In the original affine coordinates, scheme-theoretically,
\[
 F^{-1}\VerC_R(V)=X=F^{-1}\SegC_R(V).
\]
\item At every complex parameter the two border ranks and the two shortest spanning lengths coincide. Their common value is $R$ on $X$ and $R+2$ off $X$. The unique shortest Segre scheme is the diagonal image of the unique shortest Veronese scheme. Each is nonreduced. Both actual ranks exceed this common value.
\item For any complex scheme $S$ and map $S\to\mathbb A^q$, a finite locally free embedded spanning scheme of degree $R$ exists in either model precisely when the map factors through $X$. In that case the scheme in each model is unique, compatibly with arbitrary change of base. As an abstract finite scheme the universal witness over $X$ is a product with $X$.
\item Every cubic is concise and defines a normal integral hypersurface in $\mathbb P(V^*)$. All the hypersurfaces can have the same smooth hyperplane section and only isolated singularities. The construction can impose smoothness at any prescribed finite set of complex parameters. The codimension of the singular locus in each hypersurface can be required to exceed any given bound.
\item Distinct parameters give inequivalent projective tensors even under independent projective changes of basis in the three slots. Each stabilizer in $\mathrm{PGL}(V)^3$ is trivial. These assertions hold functorially over complex schemes.
\end{enumerate}
\end{theorem}

The integer $R$ and the number of variables may grow with the presentation. The fixed degree is the degree of the forms. The case $X=\varnothing$ means that the lower value is never attained. When $X$ is supported on all of affine space its defining ideal is zero, and only the lower value occurs.

\subsection{What is being represented?}

A finite scheme of length $s$ in $\mathbb P(V)$ spans a symmetric tensor if the tensor, as a functional on cubic sections, factors through restriction to the scheme. The corresponding line bundle on $\mathbb P(V)^3$ is $\mathcal O(1,1,1)$. Over a base $S$ we require a closed subscheme finite locally free of degree $s$ over $S$, and require the factorization locally on $S$. The factorizing functional is not extra data. This definition commutes with pullback of a given factorization because the pushforward of an invertible sheaf along a finite locally free map commutes with base change. On the diagonal the restriction of trilinear sections to cubic sections is surjective and has a splitting by symmetrization. Thus the two definitions agree for diagonal schemes.

The word \emph{embedded} matters. The functor records a closed subscheme in the specified ambient space, with no enumeration of its points or choice of coordinates on its algebra. The uniqueness in part (iii) includes infinitesimal deformations over a fixed parameter. Part (v) concerns the different question of whether two members of the family can be identified after the ambient coordinates are forgotten. The product group acts on the projective tensor space. The precise claim is that an element sending one member to another over $S$ forces equality of the two parameter maps and is itself the identity. Slot permutations are outside this group.

Over a field the smallest spanning length is often called cactus rank. It need not be the length of a reduced expression. In the present example the smallest spanning scheme consists of isolated simple points and a single local component. The latter moves in the ambient space even though its abstract algebra over $X$ can be fixed. A unique such scheme is consistent with many different paths of decompositions approaching the same tensor.

\subsection{A guide to the construction}

The proof proceeds in two directions. From equations to tensors it pays a known number of rank units at each step. In reverse it has to recover more than a number.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[box/.style={draw=ink,rounded corners=2pt,fill=ink!3,text width=11.2cm,align=center,inner sep=6pt,font=\small},arrow/.style={-{Stealth[length=2mm]},thick,sea}]
\node[box] (a) at (0,0) {A row $f=(f_1,\ldots,f_a)$ of equations\\$\operatorname{rank}f=\delta\in\{0,1\}$ at a complex point};
\node[box] (b) at (0,-2.15) {An affine matrix $L$ equivalent over $P$ to $I_b\oplus f$\\$\operatorname{rank}L=b+\delta$};
\node[box] (c) at (0,-4.3) {A symmetric matrix $Q$ with opposite blocks $L,L^{\mathsf T}$\\$\operatorname{rank}Q=2b+2\delta$};
\node[box] (d) at (0,-6.45) {A cubic $G(Q)$ in $4n$ variables\\Both border ranks equal $4n+2+2b+2\delta$};
\draw[arrow] (a.south)--node[right,font=\footnotesize]{Unit pivots} (b.north);
\draw[arrow] (b.south)--node[right,font=\footnotesize]{Symmetric doubling} (c.north);
\draw[arrow] (c.south)--node[right,font=\footnotesize]{Four cubes per basis vector} (d.north);
\end{tikzpicture}
\caption{Rank accounting for a single ideal. The zero rows and columns allowed in the equivalence of $L$ are omitted. Here $n$ is the order of $Q$ plus two.}
\label{in:fig}
\end{figure}

The construction of the cubic begins with the small algebra of Section~\ref{co:core}. Its multiplication pairing has a matrix containing $Q$. The cubic from this algebra alone may lose variables on specialization. To keep all variables and to control competing spanning schemes, we replace each basis vector by the sum of four new letters and add their weighted cubes. Section~\ref{ri:first} starts the proof that the added points and the original algebra can be recovered from a shortest scheme. The number four allows two projected letters to coincide while their group still spans a three-dimensional space.

Section~\ref{eq:section} recovers minors of $Q$ from the secant ideals. An essential order of operations is to prove ideal containment on the full matrix space before substituting a pencil. The determinantal ideal on that space is radical. After substitution it can be any ideal whatsoever. The proof of the main theorem in Section~\ref{ap:first} uses the unit pivots in Figure~\ref{in:fig} to stay entirely in the part of the matrix space where both ideals agree. The hypersurfaces and their equivalences are studied in Sections~\ref{geo:first} and~\ref{orb:first}. Section~\ref{ar:first} proves that every shortest marked degeneration with coefficient poles of order at most two after normalization recovers the same embedded scheme in its flat limit.

\subsection{Scope}

These are universality statements about \emph{sections}. They prescribe neither the local rings of the ambient secant varieties alone nor the complexity of deciding the border rank of a single complex cubic. A parameter appears explicitly in the input family. Asking whether some parameter realizes a threshold adds an existential quantifier that evaluating the family at a given point does not supply. Section~\ref{ex:first} makes this distinction precise.

Earlier work on high Veronese embeddings, on varieties of sums of powers and on universal sections of other tensor loci gives several comparisons. We review them in Section~\ref{lit:first}. The argument here keeps the degree three and allows the length of the finite algebra to grow. In particular the ordinary catalecticant from one slot to the other two has rank $4n$ throughout the family. The information beyond that constant comes from an exterior flattening.

\section{A cubic with a varying quadratic part}\label{co:core}

We first give the part of the construction that carries the equations.
At a single complex point its concise form is familiar. For positive
matrix rank it is the big Coppersmith--Winograd tensor \cite{coCW}.
Its interpretation as a smoothable algebra is described by Bl\"aser
and Lysikov \cite[Section~3.4]{coBL}. The issue for sections is how to
vary the tensor with the entries of a matrix while keeping track of
the algebra over a possibly nonreduced base. In particular we will
need to distinguish two operations. We can change coordinates at a
fixed point to compute a rank. We must keep the original coordinates
to compute the ideal cut out in parameter space.

\subsection{Entries and the unit slice}

Let $U$ be the complex vector space with ordered basis $z,c,x_1,\ldots,x_m$
and write $Z,C,X_1,\ldots,X_m$ for the dual basis. Put $n=m+2$.
For a symmetric $m$ by $m$ matrix $Q$ let $T(Q)\in U^{\otimes3}$ be
symmetric with entries
\begin{equation}\label{co:entries}
 T_{zzc}=1,\qquad T_{zx_i x_j}=Q_{ij}
\end{equation}
and their permutations, all other entries being zero. Its diagonal
evaluation as a cubic in the letters of $U$ is
\begin{equation}\label{co:polynomial}
 T(Q)=3z^2c+3z\sum_{i,j=1}^m Q_{ij} x_i x_j .
\end{equation}
Thus the coefficient of $zx_ix_j$ for $i\ne j$ is $6Q_{ij}$.
The map $Q\mapsto T(Q)$ is affine-linear, including over a base
algebra, with a left inverse on its image given by reading the
indicated entries. A change of basis particularly useful later is
\begin{equation}\label{co:basis}
 e_1=z,\qquad e_2=z+c,\qquad e_{i+2}=z+x_i\quad(1\le i\le m).
\end{equation}
Every $e_h$ has $Z(e_h)=1$.

The contraction by $Z$ is the bilinear form on $U^*$ with matrix
\begin{equation}\label{co:unit}
 M_Q=\begin{pmatrix}0&1\\1&0\end{pmatrix}\oplus Q .
\end{equation}
In particular at a point with $\operatorname{rank}Q=a$ it gives a
lower bound $a+2$ for ordinary border rank. Indeed contraction sends
every product tensor to a matrix of rank at most one, and a matrix
rank upper bound is closed. The bound also holds for the symmetric
version. We next produce a spanning scheme and a limiting expression
of this length. It is important to supply both arguments. In general
a finite scheme giving a linear span need not supply an approximation
by a sum of powers of the same length.

\subsection{Constant rank over a base}

Let $S$ be a complex scheme and let $Q$ now have entries in
$\mathcal O_S$. We say that $Q$ has \emph{split rank $a$} if the
minors of size $a+1$ vanish and those of size $a$ generate the unit
ideal, with the usual conventions for size zero and size greater
than $m$. This condition commutes with arbitrary base change.
For example over $\mathbb C[\epsilon]/(\epsilon^2)$ the matrix
$\operatorname{diag}(1,\epsilon)$ has rank one at the only geometric
point, but does not have split rank one. Its determinant still
records the parameter $\epsilon$.

\begin{lemma}\label{co:quotient}
Suppose that $Q$ has split rank $a$. Its kernel is locally a direct
summand, and the quotient $E=\mathcal O_S^m/\ker Q$ is a vector bundle
of rank $a$ with perfect symmetric pairing $q$ induced by $Q$.
Formation of this kernel, quotient and pairing commutes with
arbitrary base change.
\end{lemma}

\begin{proof}
At a given point select coordinate vectors whose images form a
basis modulo the radical over the residue field. In that basis the
induced pairing is nondegenerate, so the corresponding principal
block $D$ of order $a$ has unit determinant nearby. In these
coordinates write
\[
 Q=\begin{pmatrix}D&H\\H^{\mathsf T}&K\end{pmatrix}.
\]
Each entry of $K-H^{\mathsf T}D^{-1}H$, multiplied by $\det D$, is
a minor of size $a+1$. Hence this complementary block is zero
in the base ring itself. Changing basis by subtracting the first
$a$ columns with coefficients $D^{-1}H$ from the others, and doing
the transposed row operations, gives $D\oplus0$. The splitting
and the assertion on pullbacks follow in these coordinates.
For $a=0$ the hypothesis directly gives $Q=0$.
\end{proof}

\begin{proposition}\label{co:algebra}
On a base of split rank $a$ there is a finite locally free
commutative algebra $A$ of rank $r=a+2$ and a functional
$\ell:A\to\mathcal O_S$ with perfect multiplication pairing,
together with a surjection $\alpha\mapsto\bar\alpha$ from
$U^*\otimes\mathcal O_S$ to $A$, such that
\[
 \bar Z=1,\qquad
 T(Q)(\alpha,\beta,\gamma)=
 \ell(\bar\alpha\bar\beta\bar\gamma).
\]
They define a finite flat subscheme of $\mathbb P(U)_S$ in the
chart $Z=1$ which spans $T(Q)$ under the cubic Veronese map.
The diagonal copy gives a spanning scheme for the Segre map.
All these data commute with arbitrary base change.
\end{proposition}

\begin{proof}
Use the module and product rules
\begin{equation}\label{co:product}
 A=\mathcal O_S1\oplus E\oplus\mathcal O_S s,\qquad
 uv=q(u,v)s,\qquad us=0,\qquad s^2=0\qquad(u,v\in E),
\end{equation}
where $1$ is the unit. The ideal $E\oplus\mathcal O_Ss$ has zero
triple products, which verifies associativity. Let $\ell$ read the
coefficient of $s$. In the order $1,s,E$ the multiplication pairing
is the direct sum of the first block of \eqref{co:unit} and the
perfect form $q$. Send $C$ to $s$ and $X_i$ to the class of the
$i$th coordinate vector, denoted $u_i$. This gives the required
surjection. In the expression
\[
 \ell\left(\left(z1+cs+\sum_i x_i u_i\right)^3\right)
\]
the terms contributing are precisely the terms in
\eqref{co:polynomial}. Equivalently, the trilinear functional has the
entries \eqref{co:entries}.

In the affine chart use the map of algebras taking $C/Z$ to $s$
and $X_i/Z$ to $u_i$. These images and $1$ already span $A$ as a
module. The resulting closed immersion into the chart is closed
also in projective space. Indeed the source is finite over the base
and the target is separated over it, so the immersion is proper.
Trivializing by $Z$, the restrictions of linear forms are just the
specified elements of $A$. Taking their products and applying $\ell$
proves the two assertions on spans. Lemma~\ref{co:quotient} and the
displayed formulas give the base change assertions.
\end{proof}

Over any geometric point the scheme is supported at $[z]$, since
every affine coordinate has nilpotent image. Its socle is precisely
the line generated by $s$. In fact an element killing $s$ has zero
unit component, and if it kills $E$ as well then perfection forces
its vector component to vanish. For $a>0$ the Hilbert function of
the local algebra with respect to its maximal ideal is $(1,a,1)$.
For $a=0$ it is $(1,1)$, the algebra of dual numbers. In particular
the core scheme is never reduced.

\subsection{An elementary weighted simplex}

We will smooth all the core schemes on suitable open sets in the
base. The point of the following choice of coordinates is to avoid
extracting square roots of the unit coefficients of a quadratic form.
Even on a reduced base such a square root need not exist on a
nonempty Zariski open set.

\begin{lemma}\label{co:simplex}
Let $E$ be locally free of rank $a$ with perfect symmetric form $q$
over a complex scheme. Zariski locally there are $a+1$ sections
$\lambda_i$ of $E^*$ and invertible scalars $w_i$, indexed by
$0\le i\le a$, for which
\begin{align}
 W=\sum_{i=0}^a w_i &\text{ is invertible},&
 \sum_{i=0}^a w_i\lambda_i&=0,\label{co:center}\\
 \sum_{i=0}^a w_i\lambda_i(u)\lambda_i(v)&=q(u,v)
 &&(u,v\in E).\label{co:cov}
\end{align}
The evaluation map
\begin{equation}\label{co:eval}
 \mathcal O_S\oplus E\longrightarrow\mathcal O_S^{a+1},
 \qquad (b,u)\longmapsto (b+\lambda_i(u))_{i=0}^a
\end{equation}
is an isomorphism.
\end{lemma}

\begin{proof}
Work around an arbitrary point. After shrinking one can split the
form into orthogonal lines of unit norms $d_1,\ldots,d_a$.
Indeed, over the residue field some vector has nonzero norm by
polarization. Lift it, shrink so its norm is a unit, and take its
orthogonal complement by projection. Repeat on that complement.

Start with the zero space and a single weight $1$ at its origin.
Suppose we are appending a line of norm $d$ to an arrangement with
total weight $P$ invertible. On the new coordinate let all existing
functionals take the same nonzero complex value $b$. Choose $b$ so
that $d-Pb^2$ is nonzero at the chosen point, and shrink again so
that this difference is a unit. Add one functional that is zero
on the old space and takes the value $-Pb/w$ on the new coordinate,
with weight
\[
 w=\frac{P^2b^2}{d-Pb^2}.
\]
Both $w$ and $P+w=Pd/(d-Pb^2)$ are units. The weighted sum in the
new coordinate is zero and its weighted second moment is
\[
 Pb^2+\frac{P^2b^2}{w}=d.
\]
The mixed moments vanish by the old centering equation. The earlier
moments are unchanged. This proves \eqref{co:center} and
\eqref{co:cov} inductively. Finally the pullback under
\eqref{co:eval} of the diagonal pairing with entries $w_i$ is
$W\oplus q$. Taking determinants shows that the square of the
determinant of the evaluation matrix is a unit. Thus the matrix
is invertible over the base ring.
\end{proof}

For example with one vector of norm $d$, one can instead use weights
$d/2,d/2$ and evaluations $1,-1$. The freedom to vary the weights
is what allows $d$ to occur without a square root. In higher rank
the lemma uses only $a+1$ evaluations because the centered vectors
span a module of codimension one in the evaluation space.

\subsection{A simultaneous embedded smoothing}

\begin{theorem}\label{co:smoothing}
Zariski locally on any base $S$ of split rank $a$, the embedded
scheme in Proposition~\ref{co:algebra} extends over
$S\times\mathbb A^1$ to a finite locally free family of degree $a+2$.
Off $t=0$ it is the disjoint union of $a+2$ sections. They are
given in the chart $Z=1$ by the point $z$ and the vectors
\begin{equation}\label{co:arc}
 p_i(t)=z+t\sum_{j=1}^m\lambda_i(u_j)x_j+\frac{t^2}{W}c,
 \qquad 0\le i\le a .
\end{equation}
The family and this splitting remain valid upon arbitrary base
change in $S$.
\end{theorem}

\begin{proof}
Take an affine open with ring $D$ where Lemma~\ref{co:simplex}
applies and $E$ is free. In $D^{a+2}$ distinguish the first
coordinate from the remaining $a+1$ coordinates. Use the constant
vectors
\[
 \mathbf1=(1,1,\ldots,1),\quad
 L(u)=(0,\lambda_0(u),\ldots,\lambda_a(u)),\quad
 H=(0,W^{-1},\ldots,W^{-1}).
\]
By \eqref{co:eval} the three modules $D\mathbf1,L(E),DH$ form a
direct sum equal to $D^{a+2}$. In the split algebra $D[t]^{a+2}$
consider the submodule
\begin{equation}\label{co:lattice}
 \mathcal A=D[t]\mathbf1\oplus tL(E)[t]\oplus D[t]\,t^2H.
\end{equation}
It is free of rank $a+2$ because $t$ is a nonzerodivisor in any
polynomial ring, regardless of nilpotents in $D$.

The product $L(u)L(v)$ vanishes in the first coordinate. Thus it
has a unique expansion $L(b(u,v))+\alpha H$ for some vector
$b(u,v)$ and scalar $\alpha$. Taking the weighted sum of the last
$a+1$ coordinates gives $\alpha=q(u,v)$ by \eqref{co:cov}. Write
$\widetilde u=tL(u)$ and $\widetilde s=t^2H$. Multiplication in
\eqref{co:lattice} now reads
\begin{align*}
 \widetilde u\widetilde v
   &= t\,\widetilde{b(u,v)}+q(u,v)\widetilde s,\\
 \widetilde u\widetilde s&=(t^2/W)\widetilde u,&
 \widetilde s^2&=(t^2/W)\widetilde s.
\end{align*}
Hence $\mathcal A$ is a subalgebra. Its quotient by $t\mathcal A$
has exactly the rules \eqref{co:product}. The quotient is taken
in the free module \eqref{co:lattice}. Substituting $t=0$ directly
in the ambient product algebra would incorrectly discard all
the nonconstant basis elements.

Send the affine coordinates $C/Z,X_j/Z$ to $\widetilde s$ and
$\widetilde{u_j}$. They generate the algebra even as a module with
the unit, so this defines a closed immersion as before. After
inverting $t$ the algebra is the full product, and the images of
these coordinates on the factors give precisely the announced
sections. The direct sum description and the multiplication laws
make the construction compatible with arbitrary changes of $D$.
\end{proof}

\subsection{A power formula and its pole order}

\begin{corollary}\label{co:upper}
At a complex point with $\operatorname{rank}Q=a$, both the
ordinary and the symmetric border ranks of $T(Q)$ are $a+2$.
More precisely, with the data of Theorem~\ref{co:smoothing},
\begin{equation}\label{co:limit}
 t^{-2}\left(\sum_{i=0}^a w_i p_i(t)^{\otimes3}
              -W z^{\otimes3}\right)
 \ \in\ T(Q)+t\,U^{\otimes3}\otimes_{\mathbb C}D[t],
\end{equation}
where $D$ is the ring of the chosen affine open. In particular
the formula is regular at $t=0$ over the base ring.
\end{corollary}

\begin{proof}
The functional reading the coefficient of $\widetilde s$ in
\eqref{co:lattice} is, after inverting $t$, the weighted sum of
the last $a+1$ coordinates minus $W$ times the first coordinate,
all divided by $t^2$. Indeed it takes values $0,0,1$ on
$\mathbf1,\widetilde u,\widetilde s$, respectively. Apply it to
the product of three linear sections of the embedded family.
Evaluation on the split factors gives the left side of
\eqref{co:limit}, and reduction modulo $t$ gives the trilinear
functional of Proposition~\ref{co:algebra}. In terms of cubics,
the constant and first-order terms before division cancel by
\eqref{co:center}. The second-order term is \eqref{co:polynomial}
by \eqref{co:cov}. At any complex point and each $t\ne0$ the
weights can be absorbed by taking cube roots. The opposite bound
is \eqref{co:unit}.
\end{proof}

\begin{proposition}\label{co:pole}
Fix a complex point. Consider limits of finite sums
$\sum_i h_i(t)p_i(t)^{\otimes3}$ with $h_i(t)\in\mathbb C((t))$,
$p_i(t)\in U\otimes\mathbb C[[t]]$, $Z(p_i(t))=1$ and
$p_i(0)=z$. If the sum is regular with value $T(Q)$ at zero,
the least possible maximum pole order of the $h_i$ is two for
$a>0$ and one for $a=0$. These minima are attained with $a+2$
terms.
\end{proposition}

\begin{proof}
For positive rank choose $Q_{jk}\ne0$. The $zx_jx_k$ tensor entry
of each unweighted power is divisible by $t^2$. With poles of
order at most one the entry in the limit would be zero. Formula
\eqref{co:limit} attains order two. If $Q=0$, the $zzc$ entry
forces a pole of order at least one. The difference
\[
 t^{-1}\big((z+tc)^{\otimes3}-z^{\otimes3}\big)
\]
has the required limit.
\end{proof}

This estimate concerns marked sections converging to the specified
support, in the normalized affine chart. It makes no assertion
about the coefficients after a change of normalization or about
an approximation having other limiting support.

\begin{example}
For $m=1$ and $Q=(d)$ with $d$ invertible, write $x=x_1$. In
polynomial notation the two equal weights in the one-dimensional
example give
\[
 \frac{d}{2t^2}\left((z+tx+t^2c/d)^3+
 (z-tx+t^2c/d)^3-2z^3\right).
\]
Put $y=z+t^2c/d$. The sum of the first two cubes is
$2y^3+6t^2yx^2$. The constant coefficient after division is
$3z^2c+3dzx^2$. Although the displayed approximation uses $d^{-1}$,
the input cubic is linear in $d$ and continues through $d=0$.
There the minimal length drops by one, so a family of minimal
length over the whole $d$-line cannot be finite locally free.
This is the reason for using split rank strata when constructing
the schemes.
\end{example}

\subsection{The exact ranks of the core}

For comparison, we record the exact ranks before the enlargement.
The symmetric calculation is the tangent-quadric case of the
classification of reducible cubics in \cite[Theorem~4.5]{coCGV}
for positive $a$. We give a joint argument because it exhibits
the difference between the rank of a tensor and the length of the
scheme already constructed.

\begin{proposition}\label{co:exact}
For every complex symmetric $Q$ of rank $a$, the ordinary and
symmetric ranks of $T(Q)$ both equal $2a+3$.
\end{proposition}

\begin{proof}
Change the $x$ coordinates so that the quadratic form is
$\sum_{i=1}^a x_i^2$. Unused variables may be projected out since
projection fixes the tensor and sends each product to a product
or zero. The designated cubic thus becomes
\[
 3z^2c+3z\sum_{i=1}^a x_i^2.
\]
For every $i$, half the sum of $(z+x_i)^3$ and $(z-x_i)^3$ gives
$z^3+3zx_i^2$. Subtracting all these pairs leaves $3z^2c'$ with
$c'=c-az/3$. This remainder is
\[
 \tfrac12(z+c')^3-\tfrac12(z-c')^3-(c')^3,
\]
so $2a+3$ cubes suffice.

For the ordinary lower bound take any expression
$\sum_{\nu=1}^k b_\nu\otimes d_\nu\otimes f_\nu$ in the active
space of dimension $a+2$. The $b_\nu$ span the active space
because contraction in the second slot by $Z$ yields the
invertible matrix \eqref{co:unit} on that space. Choose $a+1$ of
the $b_\nu$ giving a basis modulo the line generated by $z$. There
is a covector $\gamma$ vanishing on those vectors with
$\gamma(z)=1$. Contracting the first slot against it gives a
matrix of rank at most $k-a-1$. But the matrix has the form
\[
 \begin{pmatrix}
 \gamma(c)&1&v^{\mathsf T}\\
 1&0&0\\
 v&0&I_a
 \end{pmatrix},
 \qquad v_i=\gamma(x_i),
\]
whose determinant is $-1$ even for $a=0$. Thus $k-a-1\ge a+2$.
\end{proof}

This proof uses a covector chosen from a particular decomposition.
It does not produce a fixed covector giving the same bound along
an arbitrary sequence of decompositions. In fact the border rank
computed above is strictly smaller for every $a$. Nor does the
argument assert that adjoining powers will add their number to
the exact rank. The next construction instead controls the entire
scheme attaining the minimum spanning length.

\section{Adding four powers per basis vector}\label{ri:first}

This section and the next two give a general result on finite schemes spanning a cubic. The algebra determining the cubic need not be smoothable. In particular the proof of uniqueness will use no density assertion about reduced schemes.

There are two complementary uses of a flattening. Its rank gives a length bound. At equality its image constrains the positions of the summands. The second use is familiar from algorithms for Waring decomposition \cite{ri:OO} and uniqueness via Koszul--Young flattenings \cite{ri:K}. Here the summands can coalesce, and our competitors can be families over nonreduced schemes. We need identities in the algebra of the competitor, including its nilpotent elements. We obtain them by adjoining columns \emph{before} specializing a projection. This allows us to bring two of the projected vectors together without losing the equations at points of the projection center.

\subsection{The data and the conclusion}

We work over a complex scheme $S$. Vector spaces in the description can be replaced by locally free sheaves on $S$, and we work locally wherever a basis is needed. In a vector space $U$ of dimension $n$ fix a basis $e_1,\ldots,e_n$ and let $Z\in U^*$ take value one on every $e_h$. Take a commutative unital algebra $A$ of finite locally free rank $r\ge1$ with a linear functional $\ell$ for which
\[
 A\longrightarrow A^*,\qquad x\longmapsto (y\longmapsto\ell(xy))
\]
is an isomorphism. We refer to this as a Frobenius pairing. Suppose given a linear surjection $U^*\to A$ denoted by $\alpha\mapsto\bar\alpha$, with $\bar Z=1$. The cubic tensor $T$ and the bilinear form $M$ are
\begin{align}
 T(\alpha,\beta,\gamma)&=\ell(\bar\alpha\bar\beta\bar\gamma),
 & M(\beta,\gamma)&=T(Z,\beta,\gamma).
 \label{ri:core}
\end{align}
The split rank of $M$ is $r$. Indeed the surjection onto $A$ splits locally and the restriction of $M$ to any such copy of $A$ is perfect. By split rank $k$ we mean local equivalence by invertible row and column operations to an identity block of order $k$ padded with zeros.

Take $V$ of dimension $4n$ with basis $p_{hi}$, where $1\le h\le n$ and $1\le i\le4$. Make the inclusion $U\subset V$ and define the enlarged tensor $G$ by
\begin{equation}\label{ri:enlarge}
 e_h=\sum_{i=1}^4p_{hi},
 \qquad G=T+\sum_{h=1}^n\sum_{i=1}^4 c_{hi}\,p_{hi}^{\otimes3},
 \qquad c_{hi}\in\mathcal O_S^\times .
\end{equation}
Over a point the last condition just means that all weights are nonzero. The image of $U$ consists precisely of vectors with constant coordinates within each group of four.

We use the convention that $\mathbb P(V)$ parametrizes lines. A finite locally free subscheme $D\subset\mathbb P(V)^3$ of degree $s$ over $S$ spans a tensor if, locally on $S$, its functional on trilinear sections is the composite of restriction to $D$ with a functional on the pushforward of $\mathcal O_D(1,1,1)$. The same convention in one factor uses $\mathcal O_D(3)$. These are conditions on actual factorizations. In the setting of relative linear spans over nonreduced schemes, as studied in \cite{ri:BC}, keeping track of the precise functor matters. In particular, a fibrewise statement of membership alone would be insufficient here. The choice of a functional witnessing the factorization is not part of the subscheme being counted.

\begin{theorem}[Rigidity after adjoining powers]\label{ri:rigid}
The tensor $G$ is concise on every fibre. Its minimum spanning length in the Segre model and in the cubic Veronese model is $4n+r$. In both models there is exactly one spanning scheme of that degree, and this assertion persists after every base change. In the Segre model the scheme is diagonal. Its projection to a factor is the disjoint union of the $4n$ basis sections $[p_{hi}]$ and the image of $\operatorname{Spec}_S A$ in the chart $Z=1$ of $\mathbb P(U)$ defined by $\alpha\mapsto\bar\alpha$.
\end{theorem}

Here the length bound means that every geometric fibre has the indicated minimum. The stronger assertion concerns the equality case over an entire test base, including bases on which an infinitesimal deformation could go undetected by the geometric fibres.

\begin{proof}[Existence and conciseness]
The coordinate ring of the chart on $U$ with $Z=1$ maps onto $A$, since even the images of linear forms span $A$ as a module. This gives a closed immersion in that chart. It is also closed in projective space, as the source is finite over the base and the target is separated. The basis sections are disjoint from $\mathbb P(U)$ and from one another. Formula~\eqref{ri:core} realizes $T$ by restriction to the diagonal copy of the embedded spectrum followed by $\ell$. Adding the point evaluations with weights $c_{hi}$ realizes \eqref{ri:enlarge} on the stated union.

For conciseness, contract with an arbitrary covector in one slot and reduce modulo $U^{\otimes2}$. The tensors $p_{hi}^{\otimes2}$ are independent in this quotient. Indeed in each group-by-group block an element of $U^{\otimes2}$ has all entries equal, so a diagonal matrix in $U^{\otimes2}$ must be zero. Vanishing of the contraction therefore forces every coordinate of the covector to vanish. Symmetry handles all slots.
\end{proof}

It suffices from now on to analyze spanning in the Segre model. Restricting trilinear sections to the diagonal gives all cubics, since each cubic monomial is the product of three linear forms. A symmetric spanning scheme thus gives a Segre spanning scheme of the same degree by the diagonal embedding.

\subsection{A split alternating matrix}

Let $B$ be a complex vector space of dimension three with a volume form $\omega$. Write $[b]\colon B\to B^*$ for the alternating map given by $[b](x)(y)=\omega(b,x,y)$. For $b\ne0$ it has kernel $\mathbb C b$ and image $b^\perp$, the annihilator of $b$ in $B^*$. For $\pi:V\to B$ use the linear flattening
\begin{equation}\label{ri:flatten}
 F_\pi(u\otimes v\otimes w)\colon B\otimes V^*\longrightarrow B^*\otimes V,
 \qquad x\otimes\gamma\longmapsto [\pi u](x)\otimes v\,\gamma(w).
\end{equation}
We will also use the flattenings in the other orders of the slots.

Fix $0\ne a\in B$. Choose constant vectors $b_{hi}$ satisfying
\begin{equation}\label{ri:projection}
 b_{hi}\ne0,\qquad
 \operatorname{span}_{i} b_{hi}=B,\qquad \sum_i b_{hi}=a
 \quad\text{for each }h,
\end{equation}
and take $\pi p_{hi}=b_{hi}$. To see that choices exist, take two vectors $b,d$ completing $a$ to a basis and use $b,b,d,a-2b-d$. Even two prescribed positions in a group can therefore be given equal values. The restriction of $\pi$ to $U$ is $a Z$. In particular
\[
 F_\pi(G)=[a]\otimes M+
 \sum_{h,i}c_{hi}\,[b_{hi}]\otimes p_{hi}p_{hi}^{\mathsf T}.
\]

\begin{lemma}\label{ri:split}
For any symmetric core tensor $T\in U^{\otimes3}$ with $M=T(Z,-,-)$, the matrix $F_\pi(G)$ is congruent to the direct sum of the $4n$ alternating blocks
\[
 \begin{pmatrix}0&c_{hi}\\-c_{hi}&0\end{pmatrix},
\]
the block $\left(\begin{smallmatrix}0&M\\-M&0\end{smallmatrix}\right)$ and zeros. The change of basis may be chosen independent of $T$ and the weights. For the Frobenius data the map has split rank $2(4n+r)$, with image
\begin{equation}\label{ri:image}
 \left(\bigoplus_{h,i} b_{hi}^\perp\otimes p_{hi}\right)
 \ \oplus\ (a^\perp\otimes\operatorname{im}M).
\end{equation}
\end{lemma}

\begin{proof}
A vector in the first parenthesis lying in $B^*\otimes U$ has one common covector in every group. It must annihilate all four vectors in that group, hence vanishes. This proves independence even modulo $B^*\otimes U$. Choose in each $b_{hi}^\perp$ an ordered basis whose exterior product represents $[b_{hi}]$ with the sign appropriate to the matrix convention. Choose such a pair also in $a^\perp$. Take the first pairs tensored with their respective $p_{hi}$, then the two covectors for $a$ each tensored with the whole basis of $U$. The resulting $8n+2n$ vectors extend to a basis of $B^*\otimes V$. In this basis on the output and its dual on the input we obtain the stated alternating direct sum. The final assertion follows by splitting the perfect quotient pairing in \eqref{ri:core}.
\end{proof}

There is a distinction between this splitting and a rank calculation valid just on a dense open set. The change of basis was made in an ambient space independent of the coefficients of the core. Thus it can be used to read equations in the entries of a variable $M$, including on loci of rank drop.

\section{From a length bound to equations on a finite scheme}\label{ri:aug}

We now allow a tensor $H$ with no symmetry. Suppose a finite locally free scheme $D$ of degree $s$ spans $H$ in the three-factor product. Work over the local ring $R$ of the base at any point. Write $D=\operatorname{Spec}C$ there, with $C$ free of rank $s$ over $R$. This algebra is semilocal. Indeed maximal ideals contract to the maximal ideal of $R$ by integrality, and the residue algebra over that base point has finite dimension. All three invertible sheaves from the factors can be trivialized over $C$. For each, lift a simultaneous generator at all maximal ideals by the Chinese remainder theorem. The lift generates by Nakayama's lemma and is a basis locally at every maximal ideal.

After these choices the three projective maps are given by vectors $u,v,w\in V\otimes C$, each with coordinates generating the unit ideal. In particular a coordinate of each vector is a unit at any chosen local ring of $D$, though the coordinate may depend on the point. The spanning condition supplies an $R$-linear functional $\lambda:C\to R$ with
\begin{equation}\label{ri:eval}
 H(\alpha,\beta,\gamma)=\lambda\big(\alpha(u)\beta(v)\gamma(w)\big).
\end{equation}
The argument is unchanged by scaling any vector by a unit of $C$ and making the inverse change in the functional.

\subsection{Why extra columns are needed}

For any constant projection $\pi$ define
\begin{equation}\label{ri:map}
 E_\pi:B\otimes C\longrightarrow B^*\otimes V\otimes R,
 \qquad x\otimes f\longmapsto
 (\mathrm{id}\otimes\lambda)\big([\pi u](x)\otimes v\, f\big).
\end{equation}
The notation inside the functional uses multiplication in $C$ throughout. Here and below $B$ is taken over the ground field. Formula~\eqref{ri:eval} gives
\[
 F_\pi(H)(x\otimes\gamma)=E_\pi\big(x\otimes\gamma(w)\big).
\]
Thus the ordinary columns sample $E_\pi$ only on the values of linear forms in the third slot. At the length in Theorem~\ref{ri:rigid}, the dimension of that space of forms is strictly less than the length. Allowing arbitrary $f$ will permit us to deduce equations in $C$ from their pairings with $f$.

\begin{lemma}[Augmented minor bound]\label{ri:augmented}
For every constant $\pi:V\to B$ all minors of size $2s+1$ in
\[
 \left(\ F_\pi(H)\ \big|\ E_\pi\ \right)
\]
vanish over $R$. In particular the corresponding minors of $F_\pi(H)$ vanish on the base of any such family. No condition on the position of $D$ relative to the projection center is needed.
\end{lemma}

\begin{proof}
First suppose the coordinates of $\pi u$ generate the unit ideal in $C$. The map $E_\pi$ factors through the alternating map $[\pi u]$ over $C$, followed by multiplication by $v$ and application of $\lambda$. The alternating map factors through a free $C$-module of rank two. In fact one can complete $\pi u$ to a basis of $C^3$ by choosing two additional vectors in each residue field, lifting simultaneously, and observing that the resulting determinant is a unit. The alternating map kills the first basis vector. As a map over $R$ the resulting factorization has inner size $2s$. The same factorization on the output side serves every column of the augmented matrix, so the minors vanish by Cauchy--Binet.

For the general case vary $\pi$ in the entire affine space of complex matrices, temporarily forgetting \eqref{ri:projection}. At each of the finitely many maximal ideals of $C$, the residue vector $u$ is nonzero. The complex projections killing that residue vector form a proper complex linear subspace, even if the residue field is an extension of $\mathbb C$. Outside the union of these subspaces the preceding argument applies.

Each minor is polynomial in the entries of $\pi$, with coefficients in $R$. If such a polynomial vanishes on a dense open set of complex matrices, it vanishes identically. To see this choose a complex basis of the finite-dimensional span of its coefficients in $R$ and compare the scalar coordinate polynomials. This does not pass to a reduced quotient of $R$. The identity therefore holds for every projection, including the special ones in \eqref{ri:projection}.
\end{proof}

In particular, over a field the flattening rank in Lemma~\ref{ri:split} implies $s\ge 4n+r$ for a spanning scheme of $G$. Together with the explicit construction this proves the length assertion of Theorem~\ref{ri:rigid}.

\subsection{Saturation and the functional}

\begin{lemma}\label{ri:perfect}
If $D$ spans $G$ and $s=4n+r$, the multiplication pairing
\[
 (f,g)\longmapsto\lambda(fg)
\]
on $C$ is perfect. For every projection satisfying \eqref{ri:projection} the image of $E_\pi$ is contained in \eqref{ri:image}.
\end{lemma}

\begin{proof}
On a geometric fibre, the radical of the pairing is the ideal
\[
 J=\{f\mid\lambda(fg)=0\text{ for every }g\}.
\]
It is killed by $\lambda$, by taking $g=1$. If $J$ were nonzero, \eqref{ri:eval} would descend to the closed subscheme given by the quotient by $J$. This would contradict the length bound. Thus the determinant of the pairing is a unit in $R$.

For the containment, reduce the split map $F_\pi(G)$ to an identity of size $2s$ and zeros, applying the same row operations to the extra columns. A single entry of an extra column outside the identity rows is, up to sign, a minor of size $2s+1$ using the identity block. It vanishes by Lemma~\ref{ri:augmented}. Invert the row operations to get the result.
\end{proof}

The containment is a statement about submodules over the base. Knowing only the images over its residue fields would not suffice. For example the column $(1,t)^{\mathsf T}$ over $\mathbb C[t]/(t^2)$ belongs to the span of $(1,0)^{\mathsf T}$ on the reduced point, but the determinant of the two columns is $t$.

\subsection{The equations that will separate the slots}

For a fixed group $h$ choose four scalars $d_i$ such that
\[
 \sum_i d_i b_{hi}\in\mathbb C a .
\]
The row on $B^*\otimes V$ obtained by evaluation against $d_i b_{hi}$ at $p_{hi}$ and zero on the other groups annihilates \eqref{ri:image}. On a power block this is the definition of $b_{hi}^\perp$. On $a^\perp\otimes U$ it follows from the displayed condition and the common coordinates in each group. Applying the row to \eqref{ri:map} now gives
\[
 \lambda\left(f\,\omega\left(\pi u,x,\sum_i d_i v_{hi} b_{hi}\right)\right)=0
 \quad (f\in C,\ x\in B),
\]
where $v=\sum v_{hi}p_{hi}$. By Lemma~\ref{ri:perfect} and the volume form isomorphism $\bigwedge^2 B\simeq B^*$ we obtain
\begin{equation}\label{ri:wedge}
 \left(\sum_i d_i v_{hi} b_{hi}\right)\wedge\pi u=0
 \quad\text{in }\bigwedge^2 B\otimes C .
\end{equation}
Since $G$ is symmetric, the argument after permuting the slots gives this identity for every ordered pair of distinct slots. This use of symmetry imposes no symmetry assumption on the candidate scheme.

We record the two choices needed below. With $d_i=1$ for every $i$ we have
\begin{equation}\label{ri:all}
 \left(\sum_i v_{hi} b_{hi}\right)\wedge\pi u=0 .
\end{equation}
With $b_{hi}=b_{hj}=b$ for $i\ne j$ take opposite coefficients $1,-1$ and the other two coefficients zero. Then
\begin{equation}\label{ri:pair}
 (v_{hi}-v_{hj})\, b\wedge\pi u=0 .
\end{equation}
Each equation holds for all arrays satisfying the group sums, with the extra equality of letters for \eqref{ri:pair}. Indeed in either affine parameter space the nonzero and spanning conditions are open and nonempty by the example following \eqref{ri:projection}. Polynomiality with coefficients in $C$ extends the equations as in Lemma~\ref{ri:augmented}. Consequently we may vary two letters by opposite vectors while holding the others fixed whenever this respects the indicated equality. All of these equations remain valid after localization on $D$.

\section{Local rigidity and recovery of the algebra}\label{ri:local}

We prove the uniqueness assertion of Theorem~\ref{ri:rigid}. All calculations in the first two subsections are in a local ring $L$ of $D$ with maximal ideal $\mathfrak m$. A slot is called a core slot at the residue point when its vector modulo $\mathfrak m$ lies in $U$. Our first goal is to separate points outside the core from points on it, including their possible infinitesimal directions.

\subsection{A residue point outside the core}

Suppose $v$ is outside the core at the residue point. Fix $h,i,j$ with $v_{hi}-v_{hj}$ a unit. Equation~\eqref{ri:pair} gives
\[
 b\wedge \pi u=0\qquad\text{whenever } b_{hi}=b_{hj}=b .
\]
Choose $b$ independent of $a$. In another group $g$ change two letters $b_{gk},b_{gl}$ by $+d,-d$ respectively, with $b\wedge d\ne0$. Subtracting the two identities gives
\[
 (u_{gk}-u_{gl})\,b\wedge d=0 .
\]
A nonzero scalar component of $b\wedge d$ is a unit, so $u_{gk}=u_{gl}$ in $L$. The argument also applies to the two positions in $h$ other than $i,j$. We obtain
\begin{equation}\label{ri:exceptions}
 u=\sum_g t_g e_g+\delta_i p_{hi}+\delta_j p_{hj},
 \qquad \sum_g t_g=0.
\end{equation}
Indeed substituting into the wedge equation gives $(\sum_g t_g)b\wedge a=0$. The same formula holds for $w$ with its own coefficients.

Neither $u$ nor $w$ can be a core slot at this residue point. Suppose, for example, $u$ is one. Some group of $u$ has a nonzero common residue, as $u$ is a projective vector. Interchanging $u$ and $v$ in \eqref{ri:all} at that group gives $a\wedge\pi v=0$ in the residue field for all projections with the given sums. Vary positions $i,j$ in group $h$ oppositely by a vector independent of $a$. Subtraction contradicts the unequal residues of $v$.

We next check that the two possible exceptional positions of \eqref{ri:exceptions} narrow to one. The same equation holds for each pair of positions of $v$ in group $h$ having different residues. If there are two disjoint such pairs, the coordinates of $u$ are constant on each of the two pairs separately. In each instance of \eqref{ri:exceptions} the sum condition makes the common coordinate on the complementary pair equal to $-\sum_{g\ne h}t_g$. The constants in other groups are independent of the pair chosen. Thus both pairs have the same common coordinate and $u$ lies in $U$, which is impossible.

A nonconstant list of four residues with no two disjoint unequal pairs consists of three equal entries and one exception. In fact if the most frequent value occurs twice, pairing those positions with the other two positions gives two unequal pairs, and four distinct entries also give two such pairs. Denote the unique exceptional position by $k$. All three pairs containing $k$ yield \eqref{ri:exceptions}. The complementary pairs give equality in $L$ among all three other coordinates of $u$. There can be no second nonconstant residue group of $v$, because applying \eqref{ri:exceptions} there would force group $h$ of $u$ to be constant as well.

It follows that
\[
 u=u_0+\delta p_{hk},\qquad u_0\in U\otimes L,\qquad
 Z(u_0)=0,\qquad \delta\in L^\times .
\]
The coefficient $\delta$ is a unit because $u$ is outside the core in the residue field. The same reasoning applies to $w$, and using $u$ in place of $v$ yields this description also for $v$. All three exceptions have the same position.

In particular $\pi u=\delta b_{hk}$. Write $v=\sum_g t'_g e_g+\delta' p_{hk}$. In \eqref{ri:all} for group $g$, the exceptional contribution, if present, wedges to zero. What remains is
\[
 t'_g\delta\, a\wedge b_{hk}=0.
\]
We may take $b_{hk}$ independent of $a$. Thus every $t'_g$ vanishes. Exchanging slots proves the same result for the other two vectors. The entire local scheme lies in the constant section $([p_{hk}],[p_{hk}],[p_{hk}])$. This is a containment over the base. The base itself may have nilpotents.

\subsection{A residue point on the core}

Suppose all slots are core slots at the residue point. Let $I\subseteq L$ be the ideal generated by all within-group coordinate differences in all three slots. We have $I\subseteq\mathfrak m$. We prove $I=0$.

First assume that the residue of one slot $u$ has nonzero value under $Z$. For every projection with the given group sums, the residue of $\pi u$ is then a nonzero multiple of $a$. Choose the repeated letter $b$ in \eqref{ri:pair} independent of $a$. A component of $b\wedge\pi u$ is a unit, so $v_{hi}=v_{hj}$ in $L$. This applies to every pair and also to $w$. Thus $v,w\in U\otimes L$. In a group where the common coefficient of $v$ is a unit, \eqref{ri:all} gives $a\wedge\pi u=0$ for all such projections. Varying letters oppositely gives every within-group equality for $u$.

There remains a case in which no projected vector need have a unit coordinate. Suppose the three residues in $U$ are all killed by $Z$. Then $\pi u$ has all coordinates in $\mathfrak m$ for every projection under consideration. Choose a group $h$ of $v$ with nonzero common residue, and put $t=v_{h1}$, a unit. We have
\[
 \sum_i v_{hi} b_{hi}
 = t a+\sum_i(v_{hi}-t)b_{hi}
 \ \equiv\ t a\pmod I .
\]
The error term wedges with $\pi u$ into $\mathfrak m I$. By \eqref{ri:all},
\[
 a\wedge\pi u\equiv0\pmod{\mathfrak m I}.
\]
Again vary two arbitrary letters in the same group by opposite vectors independent of $a$. Each within-group coordinate difference of $u$ lies in $\mathfrak m I$. Cycling the roles gives all generators of $I$ in $\mathfrak m I$, so $I=0$ by Nakayama's lemma. This ideal is finitely generated even when the local ring is not Noetherian.

\subsection{Splitting off the basis sections}

We have proved local containment in a disjoint union of closed subschemes of the three-factor product. Its pieces are the $4n$ indicated constant sections and $\mathbb P(U)^3$. The ideal of their union maps to zero in every local ring of $D$, hence to zero on $D$. The inverse images of these pieces are open and closed in $D$. Their finite algebras are direct summands, so they are finite locally free over the base.

Each part on a basis section has degree at most one on any fibre. None can be empty on a geometric fibre. To see this, reduce \eqref{ri:enlarge} modulo $U^{\otimes3}$. The basis cubes are independent there, because the coordinates of any tensor on $U$ are constant on each triple of groups whereas the cubes have support only at individual diagonal triples. A missing section would make its corresponding nonzero coefficient impossible. Therefore every such part has degree one, and a closed subscheme of a section finite locally free of degree one over the base is the whole section. Indeed its algebra is a quotient of the base algebra of the same local rank.

The same independence over the base forces the functional on each such section to have the prescribed coefficient $c_{hi}$ in its basis trivialization. Subtracting these terms leaves a scheme $D_0$ of degree $r$ in $\mathbb P(U)^3$ spanning $T$. Restriction from the ambient slots to $U$ loses no trilinear sections of the product on $U$, because $U$ is a direct summand.

\subsection{Recovering the multiplication from one unit slice}

Work again over a local base $R$. Write $C_0$ for the algebra of $D_0$ and $\lambda_0$ for its functional after trivializations. Let $f_i:U^*\to C_0$, $1\le i\le3$, denote the three evaluation maps. In the first unit slice,
\begin{equation}\label{ri:unitslice}
 M(\beta,\gamma)=
 \lambda_0\big(f_1(Z)f_2(\beta)f_3(\gamma)\big).
\end{equation}
The left side has split rank $r$ and $C_0$ has rank $r$. Choose a section of $U^*\to A$ and restrict both arguments to this copy of $A$. The matrix of the result is invertible. On the right side its factorization uses, in order, evaluation on a copy of $A$, multiplication by $f_1(Z)$, the multiplication pairing of $\lambda_0$, and the transpose of the other evaluation. Every map between these free modules of the same rank is an isomorphism, since their determinant product is a unit. In particular $f_1(Z)$ is a unit and $f_2,f_3$ are surjective. The kernel of $f_2$ equals that of $U^*\to A$, by taking the left kernel of \eqref{ri:unitslice}, and the right kernel gives the same assertion for $f_3$. Permuting slots gives all three assertions for every index.

Use $Z$ to trivialize each of the three line bundles, dividing $f_i$ by $f_i(Z)$ and absorbing the product into the functional. The new functional $\mu$ is still perfect under multiplication. Each normalized evaluation descends to a linear isomorphism $\phi_i:A\to C_0$ preserving the unit. We know that
\begin{equation}\label{ri:triple}
 \ell(xyz)=\mu\big(\phi_1(x)\phi_2(y)\phi_3(z)\big).
\end{equation}
Substitute $y=1$ and compare with the substitution $(1,x,z)$. This gives
\[
 \mu\big((\phi_1(x)-\phi_2(x))\phi_3(z)\big)=0
 \quad\text{for every }z.
\]
Surjectivity and perfection show $\phi_1=\phi_2$. Interchanging the roles proves that all three equal one map $\phi$. Finally compare \eqref{ri:triple} at $(x,y,z)$ and $(xy,1,z)$ to get
\[
 \mu\big((\phi(x)\phi(y)-\phi(xy))\phi(z)\big)=0
 \quad\text{for every }z .
\]
Hence $\phi$ is multiplicative. The maps into the charts $Z=1$ in the three factors are precisely the given quotient maps under this algebra isomorphism. This identifies the embedded closed subscheme itself. Since equality of such subschemes can be checked locally on the base, the identifications give the asserted uniqueness globally. The argument applies without change after arbitrary base change, completing the proof of Theorem~\ref{ri:rigid}.

\begin{corollary}\label{ri:reduced}
If $A$ on a complex fibre is nonreduced, the ordinary tensor rank and the Waring rank of $G$ are both strictly greater than $4n+r$. If $A$ is reduced on that fibre, both ranks equal $4n+r$.
\end{corollary}
\begin{proof}
Any expression with at most $4n+r$ terms would give a reduced spanning scheme of at most that length by taking the distinct projective points of its nonzero terms. Minimality and uniqueness rule this out for a nonreduced algebra. A reduced finite complex algebra is a product of copies of $\mathbb C$, so in the reduced case the displayed scheme gives a sum of powers with scalar weights, which can be absorbed over $\mathbb C$.
\end{proof}

\subsection{Unequal group sizes}

\begin{corollary}\label{ri:larger}
One can replace the four positions in group $h$ by any $q_h\ge4$, independently for each group. With $N=\sum_h q_h$, the minimum length becomes $N+r$, with the same uniqueness and base-change conclusions.
\end{corollary}

\begin{proof}
Use the sum of all $q_h$ letters to define $e_h$. The choices in \eqref{ri:projection} still exist with any prescribed two letters equal. Choose those two as $b,b$ and another as $d$ with $a,b,d$ independent. Distribute $a-2b-d$ equally among the remaining positions. Lemma~\ref{ri:split} now has $N$ power blocks, and the augmented argument is unchanged.

For the local argument, an unequal pair still forces the other slot to be constant away from that pair within the group and constant on each other group, with the sum of constants zero. Two disjoint unequal pairs are impossible. Indeed both complements have the same constant by the sum condition, and their union covers the group. A nonconstant list of length at least four with no disjoint unequal pairs has one exceptional entry. To check this, choose an unequal pair. All remaining entries are equal. If neither of the chosen entries is that common value, match them separately with two of the remaining entries, a contradiction. The complements of all unequal pairs thus force the same single exceptional position as before. The rest of the argument uses only group sums and opposite variations.
\end{proof}

\begin{example}
For $n=2$ take $A=\mathbb C[t]/(t^2)$ with $\ell$ extracting the coefficient of $t$. In a basis $z,x$ of $U$ use the dual basis to map to $1,t$ respectively. The core cubic is $3z^2x$, and $z,z+x$ form a basis satisfying the condition on $Z$. After adjoining eight powers as in \eqref{ri:enlarge}, the unique shortest spanning scheme consists of eight points and a double point. Its ordinary rank exceeds ten. On the other hand the approximation
\[
 3z^2x=\lim_{\epsilon\to0}
 \epsilon^{-1}\big((z+\epsilon x)^3-z^3\big)
\]
and the rank-twenty alternating matrix give both border ranks equal to ten. The double point and its tangent direction are forced even when the three factors in the approximating products are allowed to differ. More precisely the uniqueness assertion is about the scheme spanning the given tensor. It makes no assertion that every choice of approximating products has a flat limit spanning that tensor.
\end{example}

\section{Secant ideals on the symmetric matrix space}\label{eq:section}

We now vary the multiplication table in the core. A single exterior
flattening will compute both border ranks. Its minors on the full
tensor space and its Pfaffians on the symmetric subspace give different
ideals of equations. We will compare their restrictions before making
any nonlinear substitutions.

Let $\mathcal Q_m$ be the affine space of symmetric $m$ by $m$
matrices over $\mathbb C$. Write $Q$ for its universal matrix,
$I_j(Q)$ for the ideal of all $j$ by $j$ minors and $I_0(Q)=(1)$.
Minors larger than the matrix generate zero. There is no requirement
that the sets of rows and columns of a minor agree. Use the core
$T(Q)$ with coordinates $z,c,x_1,\ldots,x_m$ and write $n=m+2$.
Take the basis
\[
 z,\quad z+c,\quad z+x_1,\ldots,z+x_m
\]
of $U$. All its vectors have value one under $Z$. Use the embedding
$e_h=\sum_{i=1}^4 p_{hi}$ and form the tensor
\begin{equation}\label{eq:cubic}
 G(Q)=T(Q)+\sum_{h=1}^n\sum_{i=1}^4 c_{hi}p_{hi}^{\otimes 3},
 \qquad c_{hi}\in\mathbb C^\times.
\end{equation}
For now all weights are arbitrary nonzero constants. Put $H=4n+2$.
For $0\le j\le m$ let $\mathcal O_j$ and $\mathcal S_j$ be the ideals
in $\mathbb C[\mathcal Q_m]$ obtained by pulling back the ideals of the
reduced affine Segre and cubic Veronese secant cones at threshold
$H+j$, respectively. Pullback of an ideal always means the ideal
generated by its images in the new ring. No radical is taken after
pullback.

\begin{theorem}\label{eq:main}
The map $Q\mapsto G(Q)$ is an affine-linear closed embedding by
concise cubics. At each complex point the ordinary and symmetric
border ranks both equal $H+\operatorname{rank} Q$. The ideals satisfy
\begin{equation}\label{eq:contain}
 I_j(Q)I_{j+1}(Q)\ \subseteq\ \mathcal O_j\
 \subseteq\ \mathcal S_j= I_{j+1}(Q).
\end{equation}
Consequently on the open set $\operatorname{rank} Q\ge j$ both
scheme-theoretic sections are given by $I_{j+1}(Q)$. Globally the
kernel of the surjection from the ordinary section ring to the
symmetric section ring has square zero and is annihilated by $I_j(Q)$.
\end{theorem}

The first threshold $j=0$ has global equality for both cones. For
larger $j$ the theorem gives a comparison supported on lower-rank
strata. The kernel statement allows the kernel to be zero.

\subsection{The flattening in a constant basis}

We use the exterior flattening from Lemma~\ref{ri:split}. For
background on flattenings and Pfaffian equations see Landsberg and
Ottaviani \cite{eqLO,eqBundle}. Dole\v{z}\'alek and Micha{\l}ek
\cite{eqDM} develop related nonlinear constructions. The calculation
below uses only a linear flattening, with a constant choice of bases
on the entire parameter space.

Project the first slot to a three-dimensional space with basis
$a,b,f$. One convenient choice within each group sends the four
letters to $b,f,a,-b-f$.
They sum to $a$, are all nonzero and span the three-space. Thus
$\pi|_U=aZ$. The contribution of the core after projection is
$a\otimes M$, with the following symmetric matrix on the remaining
slots in the original basis of $U$.
\[
 M=T(Q)(Z,-,-)=
 \begin{pmatrix}
 0&1&0\\
 1&0&0\\
 0&0&Q
 \end{pmatrix}.
\]
Here and below, blocks in the last row and column have size $m$.
In particular the pairing matrix is available even at a point where
the quotient by its radical changes dimension.

Write $\Phi$ for the projected exterior flattening. Its matrix is
alternating on symmetric inputs. Lemma~\ref{ri:split} gives a
constant congruence putting $\Phi(G(Q))$ in the form
\begin{equation}\label{eq:normal}
 J_{\rm fix}\ \oplus\
 \begin{pmatrix}0&Q\\-Q^{\mathsf T}&0\end{pmatrix}
 \ \oplus\ 0 ,
\end{equation}
where $J_{\rm fix}$ is a nonsingular alternating matrix of size
$2H$. Indeed, the $4n$ added letters give $4n$ pairs and the
nonsingular leading submatrix of $M$ gives two more pairs. The
remaining zero block has size $12n-2H-2m=2n$. All these changes
of coordinates are independent of $Q$, since the splitting uses
the whole space of the core before applying the matrix $M$.

\begin{proof}[Rank and embedding assertions of Theorem~\ref{eq:main}]
A pure tensor maps to a matrix of rank at most two. All
$(2s+1)$-minors of the flattening therefore vanish on sums of
$s$ pure tensors and hence on their closure. The rank of
\eqref{eq:normal} at $Q$ is $2H+2\operatorname{rank}Q$. This
proves the lower bound with three independent slots. By
Corollary~\ref{co:upper}, the core needs at most
$2+\operatorname{rank}Q$ cubes in the limit. Adding the $4n$
fixed terms gives the claimed upper bound for symmetric border
rank. Symmetric approximation is also ordinary approximation.

The added squares are independent modulo $U^{\otimes 2}$, as in
Theorem~\ref{ri:rigid}. Consequently any functional annihilating
the first contraction of \eqref{eq:cubic} vanishes at every
$p_{hi}$ and is zero. Finally subtract the constant terms and
apply a fixed linear retraction $V\to U$ to each factor. Reading
the entries with labels $z,x_i,x_k$ gives a left inverse on the
parameter coordinates. Thus the map has injective linear part and
identifies $\mathcal Q_m$ with an affine linear subspace.
\end{proof}

\subsection{What the two sets of equations recover}

\begin{lemma}\label{eq:minor}
The ideal generated by the $(2H+2j+1)$-minors of the projected
exterior flattening on \eqref{eq:cubic} is exactly
$I_j(Q)I_{j+1}(Q)$. The ideal generated by its Pfaffians of
size $2H+2j+2$ is exactly $I_{j+1}(Q)$.
\end{lemma}

\begin{proof}
Constant invertible row and column transformations preserve ideals
of minors by the Cauchy--Binet formula applied in each direction.
For the ordinary minors we may therefore use the block diagonal
matrix
\[
 I_{2H}\oplus Q\oplus Q^{\mathsf T}\oplus 0.
\]
Taking all the constant pivots, any $j$-minor of the first variable
block and any $(j+1)$-minor of the second realizes their product,
with the convention that the empty minor is one.

Conversely a nonzero minor must choose the same number of rows and
columns in each block. If the two variable sizes are $u$ and $v$,
we have $u+v\ge2j+1$. We need the elementary balancing inclusion
\begin{equation}\label{eq:balance}
 I_u(Q)I_v(Q)\subseteq I_{u+1}(Q)I_{v-1}(Q)\qquad (v\ge u+2).
\end{equation}
We give the argument below. After ordering $u\le v$, if $u<j$
we apply \eqref{eq:balance} until the smaller size reaches $j$.
The larger then has size at least $j+1$. Laplace expansion gives
the desired inclusion, also when $u\ge j$ to begin with.

For the alternating assertion, ideals of size-$2k$ Pfaffians are
unchanged by constant congruence. They are coefficient ideals of
the $k$th exterior power of the corresponding two-form divided by
$k!$. In \eqref{eq:normal} select the entire fixed summand, then
the first-side indices of the desired rows of $Q$ and the
second-side indices of the desired columns. The Pfaffian is the
chosen $(j+1)$-minor times the nonzero fixed Pfaffian, up to sign.
Conversely, a nonzero Pfaffian must select equal numbers from
the two sides of the variable summand, since all its nonzero
pairings join opposite sides. Each number is at least $j+1$. The
Pfaffian is thus a scalar times a minor of size at least $j+1$,
which belongs to $I_{j+1}(Q)$.
\end{proof}

\begin{lemma}[Balancing minors]\label{eq:balproof}
Inclusion~\eqref{eq:balance} holds for every rectangular matrix
over a commutative $\mathbb C$-algebra.
\end{lemma}

\begin{proof}
For a complex vector space $W$ use the bidegree decomposition of
$\bigwedge(W\oplus W)$ with components
$\bigwedge^u W\otimes\bigwedge^v W$. Let $E$ be the degree-zero
derivation sending a generator in the second copy to the
corresponding generator in the first and killing the first.
Let $F$ perform the reverse operation. With any orthonormal basis
of $W$, and the resulting exterior monomials orthonormal, one
has $F=E^*$. Moving a chosen generator back has the same sign
as moving it forward. Also $FE-EF$ acts by $v-u$ on bidegree
$(u,v)$, as can be checked on generators and then by the
derivation rule. For $x$ in this bidegree,
\[
 \|Ex\|^2=\|Fx\|^2+(v-u)\|x\|^2.
\]
Thus if $v>u$, the transfer to bidegree $(u+1,v-1)$ is injective
and has a constant linear left inverse.

Write $D:W\to W'$ for a rectangular matrix, allowing scalar
extension to the coefficient algebra. The induced exterior map
for $D\oplus D$ commutes with transfer. In bidegree $(u,v)$ it
is consequently the composition of the transfer on the source,
the induced map in bidegree $(u+1,v-1)$ and a left inverse to
transfer on the target. The entries in bidegree $(u,v)$ are
precisely products of minors of the two indicated sizes.
The composition expresses each as a constant linear combination
of products of the new sizes. This proves the inclusion.
\end{proof}

\begin{remark}
The equality for minors in Lemma~\ref{eq:minor} describes the
contribution of this particular matrix of equations. It does
not identify the whole ordinary secant ideal on the family.
For example, at $Q=0$ and $1\le j<m$, the ideal of the displayed
ordinary minors has initial degree $2j+1$, whereas the
Pfaffian ideal has initial degree $j+1$. This difference explains
why one cannot simply read a symmetric Pfaffian as an ordinary
minor on the same family.
\end{remark}

\subsection{A reduced determinantal locus}

We recall the classical symmetric determinantal ideal statement
over $\mathbb C$, related to the second fundamental theorem for
the orthogonal group \cite{eqDP}. A proof by triangular operations
is included so that the passage from pointwise vanishing to ideal
membership is explicit. It is essential to make this passage on
the space of matrices \emph{before} imposing the affine equations
of a smaller parameter space.

\begin{lemma}\label{eq:reduced}
The ideal of all polynomial functions vanishing on the complex
symmetric matrices of rank at most $j$ is $I_{j+1}(Q)$.
\end{lemma}

\begin{proof}
Write $D$ for the vanishing ideal and $I=I_{j+1}(Q)$. Both are
homogeneous ideals stable under $Q\mapsto g^{\mathsf T}Qg$ for
$g\in\mathrm{GL}_m(\mathbb C)$, the stability of $I$ following
from Cauchy--Binet. Certainly $I\subseteq D$. If the inclusion is
strict, choose a degree with a nonzero invariant complement $W$
of the degree piece of $I$ inside that of $D$. To see that such
a complement exists, give symmetric matrices the standard
Hermitian norm from the full matrix space. The unitary group
acts isometrically by congruence, so the induced Hermitian
structure on homogeneous polynomials supplies a unitary-stable
orthogonal complement. It is stable under the differentiated
action of every skew-Hermitian matrix and hence, by complex
linearity, of every matrix. Exponentiation gives stability under
elementary shears and invertible diagonal matrices, which generate
the full linear group.

Choose a nonzero torus weight vector $P$ in $W$ with
lexicographically largest weight. Here a diagonal matrix with
entries $t_i$ gives the variable $Q_{ab}$ weight $t_a t_b$, and
we order the exponent vectors starting from the first index.
The decomposition into weight spaces preserves $W$ by linear
independence of the finitely many characters, or by interpolation
in the $t_i$. Under substitution by $g=1+\lambda E_{ik}$ for
$i<k$, the coefficient of $\lambda^d$ for $d>0$ replaces $d$
occurrences of index $k$ by index $i$. This coefficient belongs
to $W$ by interpolation and has strictly larger weight if nonzero.
It therefore vanishes. Hence $P$ is invariant under upper
unitriangular congruences.

Let $\Delta_i$ be the leading principal $i$-minor, with
$\Delta_0=1$. On the dense open set where all of these are
nonzero, successive upper unitriangular column operations and
their transposed row operations diagonalize $Q$ with entries
$\Delta_i/\Delta_{i-1}$. The restriction of $P$ to diagonals is
nonzero by invariance and density. Being a weight vector, it
restricts to a single monomial times a nonzero scalar $c$.
Thus as a rational function,
\[
 P=c\prod_{i=1}^m (\Delta_i/\Delta_{i-1})^{d_i}
   =c\prod_{i=1}^m\Delta_i^{d_i-d_{i+1}},
 \qquad d_i\ge0,\quad d_{m+1}=0 .
\]
All the differences $d_i-d_{i+1}$ are nonnegative. Indeed for
$i<m$ substitute into the rational identity the identity matrix
with rows and columns $i,i+1$ replaced in that principal block by
$\left(\begin{smallmatrix}t&1\\1&0\end{smallmatrix}\right)$.
Only $\Delta_i$ vanishes at $t=0$, and it equals $t$. A negative
exponent would give a pole of a polynomial. For $i=m$ the claim
is automatic.

If all factors with positive exponent had index at most $j$,
evaluation at $\operatorname{diag}(I_j,0)$ would give $c$,
contrary to membership in $D$. A factor of size at least $j+1$
occurs, and its Laplace expansion belongs to $I$. This forces
$P\in I$, contradicting the choice of the complement. The case
$j=m$ is immediate from the definition of $D$.
\end{proof}

\begin{proof}[Ideal assertions of Theorem~\ref{eq:main}]
Every ordinary secant equation restricts to a symmetric secant
equation, since each power is decomposable. The pointwise rank
formula and Lemma~\ref{eq:reduced} give
$\mathcal O_j\subseteq\mathcal S_j\subseteq I_{j+1}(Q)$.
All ordinary minors used in Lemma~\ref{eq:minor} vanish on the
ordinary secant by the rank-two bound on decomposables. On the
symmetric secant the flattening is alternating of rank at most
$2H+2j$. Its size-$2H+2j+2$ Pfaffians vanish there, since each
of their squares is a zero determinant at every point. This
uses reducedness of the ambient secant cone. Lemma~\ref{eq:minor}
supplies both remaining inclusions in \eqref{eq:contain}.

Localizing wherever one $j$-minor is invertible gives equality.
Finally $I_{j+1}(Q)\subseteq I_j(Q)$, so
$\mathcal S_j^2\subseteq I_j(Q)\mathcal S_j\subseteq\mathcal O_j$.
This proves both statements about the kernel.
\end{proof}

\subsection{Arbitrary test bases}

\begin{corollary}\label{eq:base}
Let $Y$ be a complex scheme with a symmetric matrix $Q$ of regular
functions such that $I_j(Q)=\mathcal O_Y$. At threshold $H+j$ the
two inverse images of the secant cones on $Y$ are the same closed
subscheme, defined by $I_{j+1}(Q)$. Moreover if a finite locally
free scheme of degree $H+j$ spans $G(Q)$ over $Y$ in either model,
then $I_{j+1}(Q)=0$ as an ideal sheaf on $Y$. These assertions hold
after arbitrary base change.
\end{corollary}

\begin{proof}
The inclusions \eqref{eq:contain} persist for generated ideals
under any homomorphism of rings, and an ideal containing a unit
still contains a unit. This settles the first assertion locally
on $Y$. For the second, apply Lemma~\ref{ri:augmented} to the
constant projection used above. Along any such family every
ordinary flattening minor of size $2(H+j)+1$ is zero. A symmetric
spanning family may be put on the diagonal of the product, as
restriction of trilinear sections there gives the cubic sections.
By the explicit minor extraction of Lemma~\ref{eq:minor} all
products in $I_j(Q)I_{j+1}(Q)$ vanish. The first factor is the
unit ideal. This proves the statement on the entire test base,
including its nilpotents.
\end{proof}

One local description is useful when applying this corollary.
On the zero scheme of $I_{j+1}(Q)$, the hypothesis on $I_j(Q)$
allows a cover by charts with an invertible principal $j$-block.
At a residue field, choose coordinate classes forming a basis
modulo the radical. The restricted pairing in this basis is
nonsingular, and its determinant stays invertible on a
neighborhood. There write
\[
 Q=\begin{pmatrix}A&B\\ B^{\mathsf T}&D\end{pmatrix},
 \qquad \det A\text{ invertible}.
\]
Block elimination gives the complementary matrix
$D-B^{\mathsf T}A^{-1}B$. Its entries times $\det A$ are bordered
minors, so it is zero in the ring itself. In particular the
radical is a direct summand on these charts, and formation of
the quotient by the radical commutes with base change. For $j=0$
the assertion simply says $Q=0$. The local description makes no
claim about the kernel of a matrix of varying rank on the original
ambient parameter space.

\section{Successive thresholds and products of ideals}\label{eq:products}

We record how the matrix calculation behaves under polynomial
changes of rows and columns. This will let a single affine
family carry several schemes, with their different orders of
vanishing recorded at successive rank thresholds. There are two
operations with different purposes. The polynomial transformations
simplify the ideals of minors. Only the original matrix entries
are used to make the cubic family affine-linear.

\subsection{A formula for several generating lists}

Let $S=\mathbb C[t_1,\ldots,t_q]$, and let $J_1,\ldots,J_h$
be ideals with chosen nonempty generating rows
$F_i=(f_{i1},\ldots,f_{iu_i})$. We may take a single zero entry
for the zero ideal. Fix positive even integers $k_i$, and define
$K_0=S$ and
\begin{equation}\label{eq:caps}
 K_l=\sum_{\substack{0\le a_i\le k_i\\
                         a_1+\cdots+a_h=l}}
             J_1^{a_1}\cdots J_h^{a_h}
 \qquad(l\ge1).
\end{equation}
A zeroth power denotes $S$. An empty sum is zero. These ideals
form a decreasing sequence because deleting one factor from
a product of positive length only enlarges the containing ideal.

Suppose that the rectangular matrix $L(t)$ has affine-linear
entries and can be changed by invertible polynomial row and
column operations to
\begin{equation}\label{eq:rows}
 I_b\ \oplus\ \bigoplus_{i=1}^h F_i^{\oplus k_i/2}
 \ \oplus\ 0 .
\end{equation}
Here $b\ge0$ and the last summand allows padding by zero rows
or columns. Define
\[
 Q(t)=\begin{pmatrix}0&L(t)\\ L(t)^{\mathsf T}&0\end{pmatrix},
 \qquad m=\#\mathrm{rows}(L)+\#\mathrm{cols}(L),
 \qquad R=4(m+2)+2+2b.
\]
Let $O(l)$ and $S(l)$ denote the ordinary and symmetric secant
ideals pulled back to the $t$-space via $G(Q(t))$, with threshold
$R+l-1$.

\begin{theorem}\label{eq:capped}
Under hypothesis \eqref{eq:rows}, for every $l\ge1$,
\begin{equation}\label{eq:K}
 K_{l-1}K_l\ \subseteq\ O(l)\ \subseteq\ S(l)=K_l .
\end{equation}
The first ideal is exactly the pullback of the minors of size
$2(R+l-1)+1$ of the projected exterior flattening used in
Theorem~\ref{eq:main}. At every complex point $t$, both border
ranks equal
\begin{equation}\label{eq:pointwise}
 R+\sum_{i:\, t\notin V(J_i)} k_i .
\end{equation}
If the entries of $L$ separate the affine coordinates by affine
linear combinations, the resulting cubic family is an
affine-linear embedding. In all cases it consists of concise forms.
\end{theorem}

\begin{proof}
Interchanging the column blocks of $Q(t)$ gives
$L(t)\oplus L(t)^{\mathsf T}$. Apply the equivalences in
\eqref{eq:rows} and their transposes. The resulting block matrix
has $2b$ unit pivots. In addition, for every $i$ it has
$k_i/2$ row blocks and $k_i/2$ column blocks with entries the
chosen generators of $J_i$. All these blocks use disjoint row
and column sets. Over any residue field each of these $k_i$
blocks has rank one when some generator is nonzero and zero
otherwise. This proves \eqref{eq:pointwise} by
Theorem~\ref{eq:main}.

On the full polynomial ring we claim
\begin{equation}\label{eq:monomial}
 I_{2b+l}(Q(t))=K_l\qquad (l\ge0).
\end{equation}
Every nonzero minor of the block matrix selects equal numbers
of rows and columns in each block, and hence at most one entry
from any row or column block. A minor of size $2b+l$ uses at
least $l$ such entries. Selecting any $l$ of them puts their
product, and hence the minor, in $K_l$. For the reverse
inclusion take one product of generators from \eqref{eq:caps}.
For each $i$ its $a_i$ factors can be read from $a_i$ distinct
blocks carrying the list $F_i$, even when several factors are
the same generator. These entries and all $2b$ pivots form a
minor equal to the product up to sign. This also covers $l=0$.
The equivalences preserve the ideals because the matrices and
their inverses have entries in $S$. This proves \eqref{eq:monomial}
without any genericity hypothesis on the generating lists.

Take $j=2b+l-1$ in Theorem~\ref{eq:main} and
Lemma~\ref{eq:minor}. Pull back the ideal identities by the
substitution $Q\mapsto Q(t)$. The result is \eqref{eq:K}, with
the asserted identification of the ordinary minors. When $j>m$
all secant equations vanish identically on the family by the
pointwise rank bound and reducedness of the parameter space.
The relevant minors and $K_l$ are zero as well. The embedding
and conciseness assertions follow directly from
Theorem~\ref{eq:main}.
\end{proof}

\subsection{Orders of contact}

For a single ideal $J$, choosing $k_1=k$ gives
\[
 S(l)=J^l,\qquad J^{2l-1}\subseteq O(l)\subseteq J^l
 \qquad(1\le l\le k).
\]
At $l=k+1$ the symmetric and ordinary sections both fill the
parameter space. The thickening given by $J^l$ is the ordinary
ideal power, even when $J$ is not radical. There is no
replacement by a symbolic power. At $l=1$ all three ideals
coincide. More generally, at every $l$ the discrepancy in
\eqref{eq:K} is a module over $S/K_{l-1}$ with square-zero
multiplication.

The increasing vanishing order can also be seen geometrically.
Recall the relation between secant equations and derivatives,
as in the prolongation methods of Sidman and Sullivant
\cite{eqSS}. If a polynomial $P$ vanishes on a secant cone at
threshold $s$ and a point $x$ has border rank at most $s-u$
in that model, then all its derivatives through order $u$
vanish at $x$. In fact, for any $a\le u$ and generators
$v_1,\ldots,v_a$ of the cone of rank-one tensors, the polynomial
\[
 P(x+\lambda_1 v_1+\cdots+\lambda_a v_a)
\]
is identically zero. The mixed coefficient of
$\lambda_1\cdots\lambda_a$ is the corresponding derivative.
Rank-one tensors span the tensor space, and cubes span the
symmetric space by polarization. Multilinearity gives the claim.
For one ideal, \eqref{eq:pointwise} implies vanishing through
order $l-1$ along $V(J)$ at threshold $R+l-1$. This alone
would not recover $J^l$ for an arbitrary presentation. The
minor identity supplies the stronger assertion for the
symmetric section.

\begin{example}[Two branches at successive thresholds]\label{eq:branches}
Take $J_1=(u)$ and $J_2=(v)$ on the affine plane, with
$k_1=k_2=2$ and $L=\operatorname{diag}(u,v)$. Here $b=0$,
$m=4$, $n=6$ and $R=26$. For both ranks the origin has value
$26$, the punctured axes have value $28$ and the complement of
the axes has value $30$. The symmetric sections, however, change
at each of the four thresholds.
\[
\begin{array}{c|c|c}
 \text{threshold}&\text{symmetric section ideal}
             &\text{ideal of ordinary flattening minors}\\ \hline
 26&(u,v)&(u,v)\\
 27&(u,v)^2&(u,v)^3\\
 28&uv(u,v)&uv(u,v)^3\\
 29&(u^2v^2)&u^3v^3(u,v)
\end{array}
\]
For instance the symmetric section at $28$ is supported on the
two axes and has an embedded contribution at their intersection.
Indeed the class of $uv$ modulo $uv(u,v)$ is nonzero and is killed
by $(u,v)$. At threshold $29$ the ideal is principal, and both
axes occur twice. The last column describes a particular set of
ordinary equations. Equality of that column with the pullback of
the full ordinary secant ideal is not used. At $28$ the two
secant sections necessarily agree away from the origin, since
there $K_2$ is the unit ideal.
\end{example}

\section{An affine pencil in the original parameters}\label{pe:start}

We next remove the hypothesis \eqref{eq:rows}. The distinction between a polynomial equivalence and an affine-linear matrix is important. All transformations used to analyze the matrix may depend polynomially on the parameters. The matrix inserted in the tensor itself must depend only affinely on them.

\subsection{Keeping the equations in one row}

Let $P=\mathbb C[t_1,\ldots,t_q]$. Two rectangular matrices of the same format over $P$ are called equivalent if one is obtained from the other by invertible row and column changes over $P$. The matrices implementing these changes have determinants in $\mathbb C^\times$. Consequently the equivalence survives specialization to every commutative $\mathbb C$-algebra.

The following construction belongs to the family of linearizations underlying determinantal representations. For background see Valiant~\cite{peVal} and Grenet, Kaltofen, Koiran and Portier~\cite{peGK}. We need equivalence of the entire rectangular presentation, including its smaller minors. Knowing only the determinant of a square presentation would be insufficient.

\begin{lemma}[Path linearization]\label{pe:path}
Let $D$ be an $a$ by $c$ matrix over $P$. Suppose its entries are given as sums of path weights from $a$ designated sources to $c$ designated sinks in an acyclic directed graph with $v$ internal vertices. Each edge label is affine-linear. Assume the sources have no incoming edges, the sinks have no outgoing edges and the lists are disjoint. Then an affine-linear $(v+a)$ by $(v+c)$ matrix is equivalent over $P$ to $I_v\oplus D$.
\end{lemma}
\begin{proof}
Number the internal vertices topologically, so the matrix $N$ of their internal edges is strictly upper triangular. Use the convention that a row specifies the initial vertex, and add labels of parallel edges. Let $B$ describe edges from sources to internal vertices, $C$ those from internal vertices to sinks, and $D_0$ direct edges. Then
\[
 A=I_v-N,\qquad A^{-1}=\sum_{j=0}^{v-1}N^j,\qquad D=D_0+BA^{-1}C.
\]
The last formula partitions the paths by the number of internal edges. When $v=0$ the correction is empty. Otherwise set
\[
 L=\begin{pmatrix} A& C\\-B&D_0\end{pmatrix}.
\]
We have the polynomial identity
\[
 \begin{pmatrix}I&0\\BA^{-1}&I\end{pmatrix}
 L
 \begin{pmatrix}I&-A^{-1}C\\0&I\end{pmatrix}
 =
 \begin{pmatrix}A&0\\0&D\end{pmatrix}.
\]
All matrices used for elimination are invertible over $P$. A final left multiplication by $A^{-1}\oplus I$ finishes the equivalence.
\end{proof}

Every polynomial matrix admits such a graph. For each nonzero monomial in each entry take a separate path between its assigned endpoints. Multiply one edge label by the coefficient. Use a direct edge for constants and linear terms. A monomial of degree $k\ge2$ needs $k-1$ internal vertices. Sharing an endpoint cannot create unwanted concatenations, since no path passes through a source or a sink. More economical path descriptions can be used without any change to the proof.

\begin{corollary}\label{pe:inject}
With the notation of Lemma~\ref{pe:path}, there is an injective affine-linear pencil $L(t)$ equivalent to $I_b\oplus D$, where $b=v+2q$. Its entries include a copy of every parameter, and it has $b+a$ rows and $b+c$ columns.
\end{corollary}
\begin{proof}
Adjoin the separate diagonal blocks
\[
 \begin{pmatrix}1&t_i\\0&1\end{pmatrix}\qquad (1\le i\le q).
\]
Their inverses have $-t_i$ in place of $t_i$. Projection onto their upper right entries gives a linear left inverse on the entire parameter space. Thus even parameters absent from the equations are retained. These blocks may be omitted if an affine-linear left inverse already exists.
\end{proof}

\begin{example}[A double point]\label{pe:double}
For $D=(t^2)$ one can take
\[
 L(t)=\begin{pmatrix}1&t\\-t&0\end{pmatrix}.
\]
The single pivot is a unit. Its complementary entry after elimination is $t^2$, and $t$ itself is visible. The matrix at $t=\epsilon$ over $\mathbb C[\epsilon]/(\epsilon^2)$ is equivalent to $\operatorname{diag}(1,0)$. Over $\mathbb C[\epsilon]/(\epsilon^3)$ the complementary entry $\epsilon^2$ survives. A construction replacing the vanishing ideal of the first row by its radical after elimination would lose exactly this distinction.
\end{example}

\subsection{Doubling and the quotient pairing}

The symmetric matrix associated with a pencil $L$ is
\begin{equation}\label{pe:Q}
 Q_L=\begin{pmatrix}0&L\\L^{\mathsf T}&0\end{pmatrix}.
\end{equation}
If $L$ has $p$ rows and $w$ columns, the matrix is the pairing on $P^p\oplus P^w$ given by
\[
 ((x,y),(x',y'))\longmapsto x^{\mathsf T}Ly'+(x')^{\mathsf T}Ly .
\]
We use the following observation to keep track of the algebra of the shortest scheme over a nonreduced base.

\begin{lemma}[A constant quotient]\label{pe:constant}
Suppose $L$ is equivalent to $I_b\oplus D$, and put $J$ equal to the ideal of all entries of $D$. Over $P/J$ the quotient of the free module by the radical of $Q_L$ has a global basis with pairing
\[
 H_b=\begin{pmatrix}0&I_b\\I_b&0\end{pmatrix}.
\]
The basis and the identification specialize along every map from $P/J$. Over $P$ the ideal $I_{2b}(Q_L)$ is the unit ideal and $I_{2b+1}(Q_L)=J$.
\end{lemma}
\begin{proof}
Write $A L B=I_b\oplus D$ with $A,B$ invertible. Congruence by $\operatorname{diag}(A^{\mathsf T},B)$ changes the off-diagonal block of the pairing to $ALB$. Reorder the coordinates to split off $H_b$. The remaining matrix is $Q_D$. Modulo $J$ this remaining block is zero, so the quotient is explicitly the free summand belonging to $H_b$. All changes are polynomial and invertible. The full determinant of $H_b$ is a unit. Bordering it by one row and one column from $Q_D$ gives each entry of $D$ up to sign. Conversely a minor of order $2b+1$ vanishes modulo $J$. This proves the assertions also when $b=0$.
\end{proof}

The use of congruence in this lemma is stronger than separate row and column equivalence of $Q_L$. It identifies the multiplication rule of the algebra as well as the ranks of the underlying linear maps.

\subsection{Size and two input conventions}

For one list $f_1,\ldots,f_a$ with a common source and $a$ sinks the order of $Q_L$ is
\[
 m=2b+1+a,\qquad b=v+2q.
\]
Hence the number of tensor variables and the first threshold are
\begin{equation}\label{pe:size}
 N=4(2b+a+3),\qquad R=N+2+2b .
\end{equation}
These are upper bounds for a construction in which unnecessary identity blocks may be omitted. They apply directly to a path presentation without expansion of the path sums. In the monomial presentation the bound counts degrees, so it can be large relative to the bit length of an exponent given in binary.

Alternatively an arithmetic circuit can be treated by introducing one variable for each gate. Impose the polynomial equation saying that this variable is the sum or product of its inputs, or equals the specified constant, and impose zero on the required outputs. The resulting list has bounded degree and linear length in the number of gates and output conditions. Elimination in topological order identifies the new quotient ring with the original one. More explicitly, the homomorphism assigning to each gate its computed polynomial is inverse, modulo the equations, to inclusion of the original variables. The identification therefore holds as schemes over any base change of the original coefficients.

There is a difference between these conventions. Gate variables preserve the abstract affine scheme and the projection back to its original coordinates. They may change the ambient affine space in which it is cut out. For the exact equality of ideals in the \emph{given} coordinates in Theorem~\ref{in:main} we always use Lemma~\ref{pe:path} without introducing gate variables.

\section{The section and its entire spanning incidence}\label{ap:first}

We now assemble the construction. The first part is a calculation of ideals in a polynomial ring. The second part determines a functor over the resulting quotient. These assertions require different arguments. In particular, equations for a reduced secant cone need not hold automatically on a nonreduced family of arbitrary spanning schemes.

\subsection{The first threshold}

Take $J=I(X)$, where throughout this proof $I(X)$ denotes the ideal defining the closed subscheme, including its nilpotent structure. Choose a nonempty row $f$ generating $J$, using $(0)$ for the zero ideal. Use Corollary~\ref{pe:inject} with $D=f$ and form $Q=Q_L$ as in \eqref{pe:Q}. Put
\[
 n=m+2,\quad N=4n,\quad H=N+2,\quad j=2b,\quad R=H+j.
\]
Here $m$ is the order of $Q$. Form the cubic $F(t)=G(Q(t))$ by \eqref{eq:cubic}. We allow any fixed basis $e_h$ with $Z(e_h)=1$ in making the embedding into $V$. Indeed the proof of Theorem~\ref{eq:main} uses that basis only to give $\pi|_U=aZ$ and to split off the added powers. The matrix of the core pairing is always written in the original $z,c,x_i$ basis. In particular all changes below are constant, independent of $t$.

\begin{proposition}\label{ap:equations}
The map $F$ is an affine-linear closed embedding, its image consists of concise tensors, and the ordinary and symmetric secant ideals at threshold $R$ both restrict to $J$. At any complex parameter the two border ranks equal
\[
 R+2\operatorname{rank} f(t).
\]
\end{proposition}
\begin{proof}
The affine-linear left inverse to the parameter map is obtained successively by reading $Q$ from the cubic, $L$ from $Q$, and the parameters from $L$. Conciseness follows from Theorem~\ref{ri:rigid}, or directly from the independence of the added squares modulo $U^{\otimes 2}$. At any complex point the rank of $Q$ is twice the rank of $L$, since its two off-diagonal blocks have images in complementary summands. Thus the pointwise formula follows from Theorem~\ref{eq:main}. For the ideals Lemma~\ref{pe:constant} gives $I_j(Q)=P$ and $I_{j+1}(Q)=J$. Apply \eqref{eq:contain} to conclude
\[
 J=I_j(Q)I_{j+1}(Q)\subseteq O(1)\subseteq S(1)=J .
\]
This proof has not taken a radical in the parameter ring.
\end{proof}

There is also a direct way to read the input equations from the ordinary flattening minors. After polynomial changes of basis the variable part of the flattening is equivalent to two copies of $Q$. The fixed pivots and the two hyperbolic parts give $2H+4b=2R$ unit pivots in total. Bordering them by a single entry of the remaining block gives each $f_i$ up to a unit. The changes of basis express these bordered minors as polynomial combinations of minors of the original flattening by Cauchy--Binet. Thus an individual input equation may be a combination of many restrictions of secant equations. It need not be the restriction of a designated minor in a fixed basis.

\subsection{The functor over the parameter space}

For a map $t:S\to\mathbb A^q$ define $\mathcal F_{\mathrm{ord}}(S,t)$ to be the set of closed subschemes
\[
 D\ \subseteq\ S\times\mathbb P(V)^3
\]
finite locally free of degree $R$ over $S$ on which the trilinear functional $F(t)$ factors locally through evaluation. Define $\mathcal F_{\mathrm{sym}}(S,t)$ with $\mathbb P(V)$ and cubic evaluation. The two sets are contravariant under pullback. A map $S\to X$ over $\mathbb A^q$ is unique if it exists because $X$ is a closed subscheme.

\begin{theorem}\label{ap:functor}
There are natural isomorphisms of set-valued functors over $\mathbb A^q$
\[
 \operatorname{Hom}_{\mathbb A^q}(-,X)
 \ \simeq\ \mathcal F_{\mathrm{sym}}
 \ \simeq\ \mathcal F_{\mathrm{ord}} .
\]
The second arrow is diagonal embedding. The universal finite family, forgetting its embedding, is
\begin{equation}\label{ap:product}
 X\times
 \left(\{1,\ldots,N\}\ \sqcup\ \operatorname{Spec} A_b\right),
\end{equation}
where the finite set has its reduced structure and $A_b$ is the algebra \eqref{co:product} on a $2b$-dimensional vector part with pairing $H_b$.
\end{theorem}
\begin{proof}
First suppose a spanning family of degree $R$ exists. Lemma~\ref{pe:constant} ensures that $I_j(Q(t))$ is the unit ideal on $S$. By Corollary~\ref{eq:base}, $I_{j+1}(Q(t))=0$ as an ideal sheaf. Since this is the ideal generated by $t^*J$, the map $t$ factors through $X$. This argument uses the length bound on a flattening over the test ring. Testing the lengths of the geometric fibres alone would give only a factorization on the reduction of $S$.

On $X$ itself the matrix $Q$ has split rank $2b$. Its quotient pairing is globally identified with $H_b$ by Lemma~\ref{pe:constant}. Proposition~\ref{co:algebra} gives the embedded spectrum of the algebra with this quotient pairing. It is free of degree $2b+2$ and its trilinear functional is the core. Theorem~\ref{ri:rigid} now gives a spanning scheme by adjoining all $N$ basis sections, and gives uniqueness over every $X$-scheme for independent tensor slots. In particular every such scheme lies on the diagonal. Restriction to the diagonal gives exactly the cubic span problem. The algebra and the marked points commute with all base changes. This identifies both functors and proves \eqref{ap:product}.
\end{proof}

This representation does not identify different embeddings of an abstract algebra by fiat. If a second embedding of a length-$R$ family spanned the same form, the rigidity theorem forces its image to equal the first as a closed subscheme. Conversely adding a choice of algebra basis to the moduli problem would introduce extra data and would generally invalidate the assertion.

\begin{corollary}\label{ap:allpoints}
At every complex parameter the unique shortest scheme in each model has length equal to the common border rank. In each model actual rank is strictly larger. If $a=\operatorname{rank}Q(t)$, then for either actual rank $r_{\mathrm{act}}$ one has
\[
 N+a+3\ \le\ r_{\mathrm{act}}\ \le\ N+2a+3.
\]
\end{corollary}
\begin{proof}
Apply Proposition~\ref{co:algebra} and Theorem~\ref{ri:rigid} at this point, now using the actual matrix rank $a$ even off $X$. The length is $N+a+2$ and the core contains the nonzero square-zero socle element $s$ of \eqref{co:product}. The scheme is nonreduced. A product decomposition of that length would give a spanning union of at most that many reduced points. Any repeated points could be combined. Minimality and uniqueness therefore exclude such a decomposition. This gives the lower bound in both models. For the upper bound add the $N$ fixed powers to the expression from Proposition~\ref{co:exact}.
\end{proof}

\subsection{More than one threshold}

\begin{theorem}\label{ap:flag}
For ideals $J_1,\ldots,J_h$ of $P$ and positive even integers $k_i$, there is a single affine-linear embedding by concise cubics with a threshold $R$ such that the symmetric ideal at $R+l-1$ is exactly $K_l$ of \eqref{eq:caps} for every $l\ge1$. The ordinary ideal contains $K_{l-1}K_l$ and is contained in $K_l$. At the initial threshold the full statement about spanning functors in Theorem~\ref{ap:functor} holds for $X=V(\sum_i J_i)$. At every complex parameter the two border ranks and the two minimum lengths equal
\[
 R+\sum_{\{i:\ t\notin V(J_i)\}} k_i.
\]
The shortest scheme is unique as in Corollary~\ref{ap:allpoints}.
\end{theorem}
\begin{proof}
Use $D$ equal to the block sum of the generating rows with the indicated multiplicities $k_i/2$ in \eqref{eq:rows}. Corollary~\ref{pe:inject} constructs the required pencil. Apply Theorem~\ref{eq:capped}. The entries of $D$ generate exactly $\sum_i J_i$, so Lemma~\ref{pe:constant} and the proof of Theorem~\ref{ap:functor} apply to the first threshold. The proof of Corollary~\ref{ap:allpoints} uses only the actual rank of $Q(t)$ at a point.
\end{proof}

\begin{corollary}[Ordinary powers of an arbitrary ideal]\label{ap:powers}
For a closed subscheme $X$ with ideal $J$ and any $d\ge1$ the schemes defined by
\[
 J,J^2,\ldots,J^d
\]
occur, in order, at consecutive symmetric cubic secant thresholds on one affine-linear space. If $X$ is not all of affine space, the gap between the two attained ranks, when both occur, can be any prescribed even integer at least $d$.
\end{corollary}
\begin{proof}
Take one ideal and a single even cap $k\ge d$. Then $K_l=J^l$ for $l\le k$ and $K_{k+1}=0$. The pointwise formula has just the two possible values $R$ and $R+k$.
\end{proof}

For a useful variant fix a positive integer $u$ and apply the first-threshold construction to the ideal $J^u$ itself. Both ordinary and symmetric sections then recover $J^u$ exactly, and so do the spanning functors. That changes the family. We do not infer that every higher ordinary threshold on the family of Corollary~\ref{ap:powers} already cuts out the same powers.

\section{A fixed smooth section at infinity}\label{geo:first}

We choose the basis and weights more carefully. This does not alter the rank formulas. It will also let us remove all projective symmetries. We continue to identify elements of $V$ with linear coordinate functions on $V^*$.

\subsection{Centering the basis}

Write $w_1,\ldots,w_{n-1}$ for $c,x_1,\ldots,x_m$ in any fixed order. In place of \eqref{co:basis} use
\begin{equation}\label{geo:center}
 e_h=z+w_h\quad(1\le h<n),\qquad
 e_n=z-\sum_{h=1}^{n-1}w_h.
\end{equation}
A linear relation among these vectors has all coefficients equal by the $w_h$ coordinates. Evaluating under $Z$ makes that common value zero. The basis satisfies $Z(e_h)=1$, and after the four-letter embedding,
\[
 z=\frac1n\sum_{h=1}^n e_h=\frac1n\sum_{h,i}p_{hi}.
\]
In particular the support point $[z]$ has no zero coordinate. Index the $N=4n$ letters in a fixed order by $\nu$ and denote the weights by $d_\nu=c_{hi}$. The common cubic on the hyperplane $z=0$ is the restriction of
\[
 D=\sum_{\nu=1}^N d_\nu p_\nu^3 .
\]
Indeed \eqref{co:polynomial} is divisible by $z$ for every $Q$.

\begin{lemma}\label{geo:infty}
One can choose distinct positive rational weights so that $D|_{z=0}$ defines a smooth hypersurface in that hyperplane. The same weights can ensure smoothness of $G(Q)$ at every member of any specified finite list of complex matrices $Q$.
\end{lemma}
\begin{proof}
Use $d_\nu=4^\nu$ to begin with. A singular point of the restriction would have gradient proportional to the coefficient vector of $z$. Thus $d_\nu p_\nu^2$ is a common scalar for all $\nu$. A zero scalar would give the zero vector. For a nonzero scalar, after projective rescaling we have $p_\nu=\pm 2^{-\nu}$ for each $\nu$. The first absolute value exceeds the sum of all remaining absolute values. No sign choice has sum zero, which contradicts the hyperplane equation.

Scale every weight by the same positive integer $a$. For fixed $Q$, the pencil $sT(Q)+tD$ has smooth member $D$ at $[s:t]=[0:1]$. The bad set is closed, by projecting the simultaneous zero set of the partial derivatives from the product with projective space. It is a proper closed subset of the projective line and hence finite. Only finitely many values $[1:a]$ are excluded for all the specified $Q$ together. The common scaling preserves smoothness on the hyperplane and distinctness of weights.
\end{proof}

\begin{theorem}\label{geo:normal}
With the choices of Lemma~\ref{geo:infty} every hypersurface in the family, even on the whole symmetric matrix space, is integral and normal. Its singular locus is finite and disjoint from the common hyperplane $z=0$. With the convention that an empty singular locus has infinite codimension, its codimension in the hypersurface is at least $N-2$.
\end{theorem}
\begin{proof}
Any singular point on the hyperplane would also be singular for the restriction there. The projective singular locus therefore misses a hyperplane. Every positive-dimensional projective subvariety meets every hyperplane by the projective dimension theorem. It follows that the singular locus has dimension at most zero.

A repeated factor would give a singular locus containing a hypersurface. Two different irreducible factors would give singular points on their intersection, of dimension at least $N-3$ in projective space. Here $N\ge8$. Thus the form is irreducible and reduced. A hypersurface is Cohen--Macaulay, and the singular locus has codimension at least two in it. Serre's criterion now gives normality \cite{geoCA}. The dimension of the hypersurface is $N-2$.
\end{proof}

Adding zero rows and columns to $Q$ increases $N$ while leaving the matrix rank and all the relevant minor ideals unchanged. The constant term of the rank formula changes by the increase in $N$. This permits the codimension bound to be prescribed independently of the input scheme. The choices of weights are made after this increase.

\subsection{The finite algebra of critical points}

A common smooth hyperplane has a second consequence. It permits the bad parameters for smoothness to be tested by a determinant on a free module, including multiplicities at critical points. We give details to distinguish this determinant from the much smaller matrices used to impose the border-rank conditions.

Let $P$ be the polynomial ring of parameters, either in the entries of the symmetric matrix or in the variables of the pencil. Choose coordinates $y_1,\ldots,y_e$ on the chart $z=1$, with $e=N-1$, by completing $z$ to a linear coordinate system. Write
\[
 g(t,y)=G(Q(t))|_{z=1},\qquad g_3(y)=D|_{z=0}
\]
in the corresponding coordinates. Thus $g_3$ is the homogeneous part of degree three in $y$ and is independent of $t$. Set
\[
 \mathcal C=P[y_1,\ldots,y_e]/(g_{y_1},\ldots,g_{y_e}).
\]

\begin{proposition}\label{geo:critical}
The $P$-algebra $\mathcal C$ is free of rank $2^e$. A homogeneous vector-space basis of
$\mathbb C[y]/(\partial g_3/\partial y_i)_{i=1}^e$, lifted to homogeneous polynomials, gives a basis throughout the family. The polynomial
\[
 \Delta(t)=\det(m_g:\mathcal C\to\mathcal C)
\]
vanishes exactly at singular members of the family. The construction commutes with arbitrary change of the parameter ring.
\end{proposition}

\begin{proof}
The leading quadrics $q_i=\partial g_3/\partial y_i$ have no common zero except the origin. This follows from Euler's identity and Lemma~\ref{geo:infty}. They form a homogeneous system of parameters in a polynomial ring in $e$ variables and hence a regular sequence. Their quotient has Hilbert series
\[
 (1-u^2)^e/(1-u)^e=(1+u)^e
\]
by the exact sequences for successive nonzero divisors. In particular the chosen basis has $2^e$ members. We justify the passage to inhomogeneous equations over $P$.

Introduce a variable $h$ and homogenize each $g_{y_i}$ to degree two in $y,h$, obtaining $B_i$ with $B_i|_{h=0}=q_i$. In $P[y,h]$ the list $h,B_1,\ldots,B_e$ is regular, by the preceding argument after polynomial extension. In the quotient by all $B_i$, multiplication by $h$ is injective. To see this directly, suppose
\[
 hL=\sum_i C_i B_i .
\]
Modulo $h$ the coefficients give a relation on the $q_i$. The first syzygies of a regular sequence are generated by the Koszul relations \cite{geoCA}. Subtract lifts of those relations, using $B_j$ in place of $q_j$. This leaves the sum unchanged and every coefficient divisible by $h$. Cancellation proves that $L$ lies in the ideal of the $B_i$.

The homogeneous lifts of the basis now generate the quotient as a $P[h]$-module. Reduce a homogeneous element modulo $h$, subtract its basis expansion and divide the remainder by $h$, lowering the degree. They are independent because reduction of a relation modulo $h$ makes every coefficient divisible by $h$, and injectivity permits cancellation as often as necessary. Specializing at $h=1$ gives the claimed free basis. Its defining isomorphism remains an isomorphism after base change.

The determinant at a complex parameter vanishes exactly when $g$ is a nonunit in the finite critical algebra there. This happens exactly when some maximal ideal contains $g$, or equivalently when a critical point lies on $g=0$. This is the singularity condition in the affine chart, and there are no singularities at infinity. The determinant commutes with base change by its matrix formula.
\end{proof}

The ideal $(\Delta)$ is the zeroth Fitting ideal of $\mathcal C/g\mathcal C$ for the displayed presentation. We use the determinant as a test and do not assert that this ideal is radical. For a finite list of desired smooth parameters the choice in Lemma~\ref{geo:infty} makes $\Delta$ invertible in a neighborhood of that list. If $X$ has finite support, the entire scheme $X$ lies in this open set, including all of its infinitesimal structure.

\subsection{A smooth cover for arbitrary parameter sets}

The fixed weights work for any specified finite set. A different uniform statement is possible if the weights vary.

\begin{corollary}\label{geo:cover}
For any pencil used in Theorem~\ref{in:main} there is an open subscheme $W\subseteq\mathbb A^q\times\mathbb G_m$ with smooth surjective projection to $\mathbb A^q$ on which the forms $T(Q(t))+aD$ are all smooth. The ordinary and symmetric sections over $W$ both equal $X\times_{\mathbb A^q} W$, as do the two spanning functors at the first threshold.
\end{corollary}
\begin{proof}
Take the open of smooth members. Its projection is smooth as the restriction of a smooth projection. Every geometric fibre is nonempty by the pencil argument in Lemma~\ref{geo:infty}. For the secant equations one can work on the whole product with $\mathbb G_m$. The exterior flattening still splits, with every fixed pair scaled by a unit where appropriate. Thus $I_j I_{j+1}$ is contained in the ordinary pullback. For the reverse inclusion work first over $\mathcal Q_m\times\mathbb G_m$. Each symmetric secant equation vanishes on the rank-$\le j$ locus times the torus. Expanding in powers of $a$ and using Lemma~\ref{eq:reduced} puts every coefficient in $I_{j+1}$. Now pull back to the pencil where $I_j$ is the unit ideal. The proof of Theorem~\ref{ap:functor} applies with invertible weights over the base. Restriction to $W$ proves the claim.
\end{proof}

This cover need not be a single affine-linear section consisting entirely of smooth members. Its extra coordinate is free, and passage to an open subset is part of the statement.

\section{Recovering the parameter up to independent changes of basis}\label{orb:first}

A family of pairwise different tensors may contain many presentations of the same tensor in different coordinates. We show that this cannot happen here with the centered basis and the weights of Lemma~\ref{geo:infty}. The argument will recover the entire matrix $Q$ from its projective orbit within the family, including infinitesimal parameters transverse to a rank stratum.

Let $G_Q$ denote \eqref{eq:cubic} in the basis \eqref{geo:center}. Put $\mathcal G=\mathrm{PGL}(V)^3$. It acts on $\mathbb P(V^{\otimes3})$ by changing the three slots independently. The line $[G_Q]$ exists as a morphism on matrix space. For example, projection modulo $U^{\otimes3}$ gives a nonzero constant vector, so a fixed linear functional takes value one on the whole family after scaling the functional.

\begin{theorem}[Independent changes of coordinates]\label{orb:main}
For every complex scheme $S$, symmetric matrices $Q,Q'$ of order $m$ over $S$, and $g\in\mathcal G(S)$, one has
\[
 g[G_Q]=[G_{Q'}]\quad\Longleftrightarrow\quad Q=Q'\ \text{ and }\ g=1.
\]
Equivalently, the map
\[
 \mathcal G\times\mathcal Q_m\longrightarrow\mathbb P(V^{\otimes3}),
 \qquad (g,Q)\longmapsto g[G_Q]
\]
is a monomorphism of schemes.
\end{theorem}

We first prove the assertion on a split rank stratum. Extending it across all ranks requires a separate argument. For example, a matrix over the dual numbers can have no split rank, so its algebra of the type \eqref{co:product} need not be a vector bundle.

\subsection{An intrinsic section of the local component}

For a finite locally free algebra $A$ of rank $r$ in characteristic zero define the normalized trace by
\[
 \tau_A(x)=\frac1r\operatorname{Tr}(m_x:A\longrightarrow A).
\]
It is preserved by isomorphisms of algebras and commutes with base change. For the algebra \eqref{co:product} this trace is the projection onto the unit coefficient. Indeed multiplication by the radical summands raises the filtration by the three displayed degrees, so its matrix has zero diagonal. In this case $\tau_A$ is an algebra homomorphism. Thus it defines a section of the finite component without any choice of origin on the base or reduction of that base. The corresponding point of $\mathbb P(U)$ is $[z]$, since $Z$ takes value one and $C,X_i$ all take value zero after applying the trace.

\begin{lemma}\label{orb:split}
The conclusion of Theorem~\ref{orb:main} holds when $Q,Q'$ have the same split rank over $S$.
\end{lemma}
\begin{proof}
We work locally on $S$. A projective change of coordinates can be lifted locally to an invertible matrix, since the group is the open of invertible matrix classes in a projective space. Write the lifts as $g_1,g_2,g_3$. Projective equality means tensor equality up to an invertible scalar.

Each of the two tensors has the spanning scheme of Theorem~\ref{ri:rigid} over the base. Transport by the three changes of basis preserves the spanning property, and equality up to a unit does also. By uniqueness, the first scheme is sent to the second as an embedded scheme. Each is the disjoint union of $N$ copies of the base and one component of degree at least two with geometrically local fibres. On every geometric fibre the last component is distinguished from the others by its length. It is preserved over the base because the components are open and closed and the inverse images of the wrong summands have empty underlying space. The $N$ sections are permuted, with a permutation $\sigma$ locally constant on the base. This permutation is common to the three slots because both configurations consist of diagonal points.

The isomorphism on the remaining component preserves the trace section. Consequently all three projective matrices preserve $[z]$. Each $g_i$ is monomial in the $p_\nu$ basis, with
\[
 g_i p_\nu=u_{i\nu} p_{\sigma(\nu)},\qquad u_{i\nu}\in\mathcal O_S^\times.
\]
Since every coordinate of $z$ equals $1/n$, preservation of its line makes the $u_{i\nu}$ independent of $\nu$ for each $i$. After rescaling lifts, all three maps are the same permutation matrix $P_\sigma$.

It remains to compare the weights, taking account of the transformed core. The tensor supported by the large component of the original spanning scheme belongs to the span of that component. After transformation the component is the target core scheme in $\mathbb P(U)^3$. Hence the transformed core tensor belongs to $U^{\otimes3}$ over the base. Explicitly, every trilinear section with a factor annihilating $U$ restricts to zero there. The submodule $U$ is split, so these vanishing statements suffice.

The $p_\nu^{\otimes3}$ are linearly independent modulo $U^{\otimes3}$, since an array in the latter space is constant on each triple of groups. Comparing the two expressions modulo this submodule gives, for one common unit $\lambda$,
\[
 d_\nu=\lambda d_{\sigma(\nu)}\qquad(1\le \nu\le N).
\]
All weights are positive rational constants, so on any nonempty chart $\lambda$ equals a positive rational constant. Multiplication around a permutation cycle gives $\lambda^k=1$ for its length $k$, hence $\lambda=1$. Pairwise distinctness gives $\sigma=1$. Equality of the cores now gives $Q=Q'$ by \eqref{co:entries}. These conclusions are independent of the local lifts.
\end{proof}

\subsection{Detecting transverse infinitesimal directions}

Let $\mathcal E$ be the equality scheme in
$\mathcal Q_m\times\mathcal Q_m\times\mathcal G$ defined by
$g[G_Q]=[G_{Q'}]$. It is closed because projective space is separated. Its projection $p$ onto the first matrix has the section
\[
 i(Q)=(Q,Q,1).
\]
On complex points there are no others. In fact equality of projective orbits preserves border rank and therefore matrix rank by Theorem~\ref{eq:main}. Lemma~\ref{orb:split} then applies. We next show that even an infinitesimal movement in the second matrix and the group with the first matrix fixed is impossible.

\begin{lemma}\label{orb:tangent}
For each complex point $Q$ the Zariski tangent space to $p^{-1}(Q)$ at $i(Q)$ is zero.
\end{lemma}
\begin{proof}
Let $B=\mathbb C[\epsilon]/(\epsilon^2)$. A tangent vector gives a matrix $Q'$ over $B$ reducing to $Q$ and an element $g$ reducing to the identity with $g[G_Q]=[G_{Q'}]$. Write $j=\operatorname{rank}Q$. The constant tensor $G_Q$ has a spanning family of degree $H+j$ over $B$. Its transform is a spanning family for $G_{Q'}$. Since a $j$-minor of $Q'$ is a unit, Corollary~\ref{eq:base} forces every $(j+1)$-minor of $Q'$ to be zero in $B$. Thus $Q'$ has split rank $j$, including when $j=0$ or $j=m$. Lemma~\ref{orb:split} applies and gives the constant lift and the identity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{orb:main}]
We show that $i$ is an isomorphism onto $\mathcal E$. It is a closed immersion, since $p$ is separated. Its image contains all closed points, so by finite type over $\mathbb C$ it is the entire underlying space. At a closed point let $A$ be the local ring of matrix space, $B$ the local ring of $\mathcal E$, and $J$ the kernel of $B\to A$ given by the section. The projection splits this homomorphism. Thus as $A$-modules
\[
 B=A\oplus J,\qquad
 \mathfrak m_B=\mathfrak m_A\oplus J.
\]
In the local ring of the fibre the maximal ideal is $J/\mathfrak m_A J$. The dual of its quotient by its square is the tangent space in Lemma~\ref{orb:tangent}. It follows that
\[
 J=\mathfrak m_AJ+J^2=\mathfrak m_B J .
\]
The rings are Noetherian, so Nakayama's lemma gives $J=0$. The coherent ideal of the section therefore vanishes at every closed point and hence vanishes. This proves the functorial equality for all bases by pulling back the equality scheme. Applying it to the quotient of two group elements gives the assertion about the monomorphism.
\end{proof}

\begin{corollary}\label{orb:transverse}
The differential of $Q\mapsto [G_Q]$ is injective modulo the tangent space of the independent-slot orbit at every complex point. The same holds for every injective affine-linear pencil used above. In particular all projective linear automorphisms of the associated cubic hypersurfaces are trivial.
\end{corollary}
\begin{proof}
A monomorphism is injective on dual-number points. At $(1,Q)$ this gives an injective differential on the direct sum of the Lie algebra of $\mathcal G$ and the matrix tangent space. The differential of the orbit map gives the orbit tangent space in characteristic zero. The pencil has injective linear part. Finally a linear projective automorphism preserving the cubic hypersurface preserves its equation up to scalar, and hence gives a diagonal triple stabilizing the projective tensor. Theorem~\ref{orb:main} forces the identity.
\end{proof}

There is also a version with free coordinate changes. The scheme-theoretic inverse image of the projectivized ordinary secant cone, under the map
\[
 \mathcal G\times\mathbb A^q\longrightarrow\mathbb P(V^{\otimes3}),
 \qquad(g,t)\longmapsto g[F(t)],
\]
is $\mathcal G\times X$, with its product scheme structure. Indeed the ideal sheaf of that reduced projective secant is invariant under the group action. The action is an isomorphism on the product when the group coordinate is retained, and carries the reduced product with the secant to itself. Pull back along the map before action. For the symmetric problem use the diagonal projective group instead. There are no identifications among the indicated parameterized tensors by Theorem~\ref{orb:main}. This assertion does not require existence of a global geometric quotient.

\begin{proof}[Completion of the proof of Theorem~\ref{in:main}]
Use the one-row pencil of Section~\ref{ap:first}, adding zero coordinates to $Q$ in advance for the desired codimension. Choose the basis \eqref{geo:center} and the weights of Lemma~\ref{geo:infty}. Proposition~\ref{ap:equations}, Corollary~\ref{ap:allpoints} and Theorem~\ref{ap:functor} give parts (i)--(iii). Theorem~\ref{geo:normal} gives part (iv). Theorem~\ref{orb:main} and the left inverse of the pencil give part (v).
\end{proof}

\section{What a shortest degeneration must recover}\label{ar:first}

A family of reduced schemes can have a flat limit whose span is smaller than the limit of the spans. For this reason the uniqueness of a finite spanning scheme is not by itself a statement about all degenerations. We give a result for degenerations with a bound on the orders of their coefficients. The bound is achieved on the whole family, and we determine the optimal order.

Work over $D=\mathbb C[[t]]$ with fraction field $K=\mathbb C((t))$. Fix $Q$ of rank $a$, put $r=a+2$, and let $s=N+r$. A marked degeneration of length $s$ is an expression
\begin{equation}\label{ar:expression}
 B(t)=\sum_{i=1}^{s} h_i(t)\,u_i(t)\otimes v_i(t)\otimes w_i(t)
       \quad\text{with}\quad B(0)=G_Q ,
\end{equation}
where $B(t)$ is regular, $h_i\in K$ and the three vectors of each term lie in $V\otimes D$ with nonzero reductions. Each vector is thereby normalized up to a unit for its projective point. We measure the largest pole among the $h_i$, assigning order zero to regular coefficients. Multiplication of any factor by a unit does not change the order. The parameter $t$ is fixed, so a ramified reparametrization can change the numerical bound. The symmetric version uses equal vectors in all three slots.

\begin{theorem}\label{ar:main}
In either model, the smallest possible maximum pole order in \eqref{ar:expression} is two for $a>0$ and one for $a=0$. For every expression of maximum pole order at most two, the flat closure of its $s$ marked projective points has special fibre equal to the unique shortest spanning scheme of $G_Q$. Exactly one point specializes to each added basis point. The other $r$ points specialize to the core support, with the full embedded algebra of Proposition~\ref{co:algebra}.
\end{theorem}

The assertion concerns all marked expressions with this pole bound. In particular we do not assume their weights at the added points to be constant or their other factors to lie in the core space.

\subsection{A finite closure and equations on its special fibre}

The generic tensor has rank exactly $s$. Indeed a size-$2s$ minor of the exterior flattening at $t=0$ is a unit, by Lemma~\ref{ri:split} for any fixed projection satisfying \eqref{ri:projection}. A shorter expression at the generic point is impossible. Hence all coefficients are nonzero and all marked triples are distinct over $K$.

Choose a linear form in each slot nonzero on all limiting points in that slot. On the resulting product of affine charts divide each vector by its chosen coordinate, absorbing the units in the weights. Let $C\subset D^s$ be the algebra generated by the coordinate lists of the marked triples. Here $D$ is embedded diagonally. The algebra is a finite free $D$-module since it is a submodule of a free module over a discrete valuation ring. Its generic fibre is $K^s$ because the points are distinct and interpolation separates them. Thus its rank is $s$. The spectrum of $C$ is the flat closure of the points in this chart, and also in the product of projective spaces since it is finite over $D$. The special fibre is given by $C/tC$, which can be nonreduced even though the image of $C$ in $\mathbb C^s$ is reduced.

\begin{lemma}\label{ar:localize}
The special fibre of this closure is contained scheme-theoretically in the disjoint union of the diagonal basis points and $\mathbb P(U)^3$. At most one generic point can specialize to each diagonal basis point. This holds without a pole bound.
\end{lemma}
\begin{proof}
Let $u,v,w$ now denote the vectors of coordinates with entries in $C$. For a fixed projection $\pi$ satisfying \eqref{ri:projection}, the matrix $F_\pi(B(t))$ has a unit minor of size $2s$ and rank $2s$ over $K$. Its image over $D$ is a direct summand. Indeed elimination at the minor leaves a complementary block zero over $K$, hence zero over $D$. Over $K$ the image is the direct sum of the images of the $s$ summand matrices, since each has rank at most two. Consequently each column of $[\pi u_i]\otimes v_i$, as a map from the three-space to $B^*\otimes V$ with $B$ the projection space, belongs to that image over $K$. Here $w_i$ is nonzero and $h_i$ is invertible over $K$.

Choose an annihilating row of the special image as in \eqref{ri:wedge}. It lifts to an annihilating row over $D$ because the image is split with its given special fibre. Apply the lift to the columns just described. The resulting list is zero in $K^s$ and has entries in the subalgebra $C$. Hence it is zero in $C$ itself. Reducing in $C/tC$ gives \eqref{ri:wedge} on the full special scheme. This works with all orders of the three slots since the special tensor is symmetric. Varying projections gives the specializations \eqref{ri:all} and \eqref{ri:pair} by the same polynomial argument as before.

The local calculations of Section~\ref{ri:local} through the containment in the disjoint union use only these wedge equations. They apply here without assuming that the special scheme spans. In particular its part at any basis point has length at most one.

To relate lengths to the marked points, group the sections by their reductions in the chosen affine chart. Two sections with distinct reductions have comaximal ideals over $D$ because some coordinate difference is a unit. The finite intersections of the section ideals of different groups are therefore comaximal. The Chinese remainder theorem splits the closure into these groups, each free of rank its number of sections by the same evaluation argument. This proves the last assertion.
\end{proof}

\subsection{Forcing all the basis points}

Write $\rho:V\to V/U$ for the quotient. The images of the $N$ cubes $p_{hi}^{\otimes3}$ under $\rho^{\otimes3}$ are linearly independent. In fact the quotient is the direct sum over groups of the four-dimensional spaces modulo their all-ones lines. Within each summand the first three images are a basis, and the fourth is minus their sum. In a relation among the four cubes, looking at a mixed coefficient first forces the fourth weight to vanish. The other three coefficients then vanish separately.

\begin{lemma}\label{ar:extract}
If all poles have order at most two, each basis point occurs once in the special fibre. The corresponding terms are regular and their limits are exactly the prescribed weighted cubes.
\end{lemma}
\begin{proof}
Apply $\rho$ in all three slots of \eqref{ar:expression}. A point reducing to the core product has all three projected vectors divisible by $t$. Its projected weighted contribution is divisible by $t$ because of the pole bound. The remaining terms reduce projectively to distinct basis triples by Lemma~\ref{ar:localize}. If any of their weights had a pole, the coefficient of the largest negative order would contradict independence of the projected cubes. They are therefore regular. Comparing the constant coefficient with $\rho^{\otimes3}G_Q$ proves that every point is present with exactly its required scalar after accounting for the unit normalizations. Lifting from the quotient gives the asserted limits because the reductions of these projective triples are already known.
\end{proof}

\subsection{Regularity of the functional on the remaining closure}

Subtract the $N$ regular terms from Lemma~\ref{ar:extract}. The residual regular tensor $T_t$ has special value $T(Q)$ and is expressed by exactly $r$ generic products. Let $C'$ be the free algebra of rank $r$ of their closure. We show that the weighted functional on its generic fibre is regular on $C'$.

Choose one covector $L$ nonvanishing on all reductions in the three slots and on $z$. Normalize all residual vectors to have $L$-value one. The contraction $T(Q)(L,-,-)$ has rank $r$, because the class of $L|_U$ in the local core algebra has nonzero unit coefficient and thus is a unit. Choose lifts $\alpha_1,\ldots,\alpha_r\in V^*$ of a basis of that algebra under restriction and quotient. The matrix
\[
 M=(T_t(\alpha_i,\alpha_j,L))_{i,j}
\]
is invertible over $D$ by the perfect pairing at the special point. Let $A_i,B_j$ denote evaluation lists in $D^r$ of these covectors on the first and second slots, and let $\lambda:K^r\to K$ sum coordinates with the residual weights. Then $M_{ij}=\lambda(A_i B_j)$, with coordinatewise multiplication. Each list of $r$ vectors is a basis of $K^r$ over $K$.

Let $E$ be the $D$-span of the $A_i$. A vector $x\in K^r$ belongs to $E$ precisely when all $\lambda(x B_j)$ are regular, by invertibility of $M$ over $D$. Every first-slot coordinate list belongs to $E$ by regularity of $T_t$. In particular $\mathbf1\in E$ by the normalization. Multiplication by any third-slot coordinate list $y$ preserves $E$ because $\lambda(y A_i B_j)$ is an entry of a regular contraction of $T_t$. Thus all third-slot lists belong to $E$ as well. The lists of the $\alpha_i$ in that third slot form a $D$-basis of $E$. Their pairings with the $B_j$ have invertible matrix by the same special pairing, now contracting the first slot with $L$. Therefore $E$ is a unital algebra, as it is spanned by elements whose multiplication preserves it.

Finally pair the first-slot basis against the third-slot basis using $\lambda$. This matrix too is invertible over $D$, by contracting the second slot with $L$. For any second-slot coordinate list $y$, the values of $\lambda(y A_i)$ are regular, so expansion in the third-slot basis puts $y$ in $E$. We have proved both inclusions $C'=E$, since the $A_i$ are themselves coordinate combinations. The functional is regular there because $\lambda(A_i)=T_t(\alpha_i,L,L)$. It follows that the special scheme spans $T(Q)$. Together with the isolated sections it spans $G_Q$, and Theorem~\ref{ri:rigid} determines its embedded special fibre.

\begin{proof}[Completion of the proof of Theorem~\ref{ar:main}]
The preceding argument proves the assertion about the closure. In particular all $r$ residual triples reduce to $([z],[z],[z])$. Pick extensions to $V$ of the dual coordinate forms $Z,C,X_j$ of the core. For $a>0$ choose $Q_{jk}\ne0$. In the contraction with $Z,X_j,X_k$ the unweighted residual products are all divisible by $t^2$. Poles of order at most one would yield zero in the limit, contrary to \eqref{co:entries}. When $a=0$ the contraction with $Z,Z,C$ similarly requires a pole of order at least one. The upper bounds are attained by Proposition~\ref{co:pole} together with the constant basis cubes. These symmetric expressions also work in the ordinary model.
\end{proof}

The third power of $t$ in Lemma~\ref{ar:extract} is where the restriction enters. Terms with poles of order three could contribute to the quotient in the constant coefficient. We make no assertion here about recovery of the full limiting scheme for those expressions.

\subsection{Weights at the isolated sections without a pole bound}

One can recover the limiting coefficient of any basis point that occurs, even when the other weights have arbitrarily large poles. This also gives an exact support criterion for the flat closure to span.

\begin{lemma}\label{ar:inverse}
In \eqref{ar:expression}, suppose the $i$th triple specializes to the diagonal point of $p_\nu$. Normalize each of its three factors to reduce to $p_\nu$. Then $h_i$ is a unit of $D$ and $h_i(0)=d_\nu$, the prescribed coefficient of $p_\nu^{\otimes3}$.
\end{lemma}
\begin{proof}
Fix an admissible projection as in \eqref{ri:projection}. Write $M=F_\pi(B(t))$ and let $A_i$ be the flattening of the \emph{unweighted} product in position $i$. Since $M$ has split rank $2s$, it has a generalized inverse $L$ over $D$ satisfying $MLM=M$. For example, use elimination to put it into identity and zero blocks and invert the changes of coordinates in reverse order.

Over $K$ write $M=\sum_i h_i A_i$. The image spaces of the $A_i$ are independent, each of dimension two. For $y$ in the image of $A_i$ we have $MLy=y$. Comparing its components in this direct sum gives $h_i A_i Ly=y$. Consequently
\begin{equation}\label{ar:inverseid}
 A_i L A_i=h_i^{-1} A_i .
\end{equation}
At zero let $A_*$ denote the flattening of $p_\nu^{\otimes3}$. By hypothesis $A_i(0)=A_*$, which has rank two. In the decomposition of $M(0)$ the image of this block is independent of the other added blocks and of the whole core image, by \eqref{ri:image}. The same argument applied to $M(0)L(0)M(0)=M(0)$ gives
\[
 A_* L(0) A_* =d_\nu^{-1} A_* .
\]
Choose an entry of $A_i$ with nonzero constant term. The ratio of the corresponding entries in \eqref{ar:inverseid} proves $h_i^{-1}\in D$ with nonzero constant term $d_\nu^{-1}$. This proves the lemma.
\end{proof}

\begin{corollary}\label{ar:iff}
For a shortest marked degeneration of arbitrary pole order the following are equivalent.
\begin{enumerate}
\item Its special scheme spans $G_Q$.
\item Its special scheme is the unique shortest spanning scheme of $G_Q$.
\item Each of the $N$ diagonal basis points occurs among the specializations of the marked triples.
\end{enumerate}
\end{corollary}
\begin{proof}
The first assertion implies the second by Theorem~\ref{ri:rigid}, and the second implies the third by the support of the explicit scheme. Given the third, Lemma~\ref{ar:localize} gives precisely one section at each such point. Lemma~\ref{ar:inverse} supplies all their weights. Subtract them and apply the regularity argument for the remaining $r$ products above. That argument used only regularity of the residual tensor, its value at zero and the number of residual products. It gives the first assertion.
\end{proof}

In particular a failure of spanning in this family would have to lose an isolated basis point entirely. Coalescence of points on the core alone cannot produce that failure if all the basis points are retained.

\section{Lengths, contact orders and feasibility}\label{ex:first}

The construction permits precise tests of what information survives on a linear space. We give a version on a line with a sharp length bound within the matrix family. A second example shows how an intersection supported at a single parameter can have exponential length in the dimension of the tensor variables. We then describe a decision problem for affine families.

\subsection{Every finite subscheme of the line}

The symmetric doubling of a rectangular pencil makes rank jumps even. In one variable one can use a symmetric pencil directly, reducing the dimension and obtaining a jump of one.

\begin{theorem}\label{ex:line}
Let $p(T)$ be any monic complex polynomial of degree $m\ge1$. There is an affine line of concise cubics in $N=4(m+2)$ variables such that the following statements hold for $R=5m+9$.
\begin{enumerate}
\item Both secant cones at threshold $R$ cut out exactly $(p)$ on the line. The two spanning functors of length $R$ are represented by $\operatorname{Spec}\mathbb C[t]/(p)$.
\item The two border ranks equal $R$ at the roots and $R+1$ elsewhere. All members at the roots are smooth hypersurfaces, and the projective tensors on the entire line are pairwise inequivalent under independent changes of coordinates.
\item Among lines in this matrix family of order $m$ with finite intersection at this threshold, the largest length of the symmetric section is $m$. The same maximum holds for the ordinary section on lines avoiding matrix rank below $m-1$.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $B=\mathbb C[T]/(p)$ with basis $1,T,\ldots,T^{m-1}$ and let $\lambda$ extract the coefficient of $T^{m-1}$ in the remainder. The Gram matrix $D$ of $\lambda(uv)$ is invertible. In fact its entries before the antidiagonal vanish and the entries on the antidiagonal are one. If $C$ denotes multiplication by $T$, then $DC=C^{\mathsf T}D$ by associativity. Therefore
\[
 Q(t)=D(tI_m-C)
\]
is a symmetric affine pencil with invertible leading coefficient. Multiplication by $T$ is cyclic with minimal polynomial $p$ of degree $m$, so $\det Q(t)=\det(D)p(t)$. At every root $\alpha$ the cokernel of $\alpha I-C$ is the one-dimensional quotient $B/(\alpha-T)B$. This holds also at a multiple root. Thus $I_{m-1}(Q)$ is the unit ideal in $\mathbb C[t]$, and $I_m(Q)=(p)$.

Apply Theorem~\ref{eq:main} at $j=m-1$. Here $H+j=4(m+2)+2+m-1=5m+9$. The same argument as in Theorem~\ref{ap:functor} applies because the rank is split on the zero scheme of $p$ and Corollary~\ref{eq:base} forces $p=0$ on any base admitting a spanning family of this length. Choose centered basis and weights for the finite list of roots. Theorems~\ref{geo:normal} and~\ref{orb:main} apply.

Finally on any line $Q_0+tQ_1$ the determinant has degree at most $m$. If it is not identically zero, its principal ideal gives a scheme of length at most $m$ by the symmetric ideal identity. Under the stated rank restriction the ordinary ideal agrees. The construction attains length $m$.
\end{proof}

For $p=t^m$ the entire length is concentrated at zero. The map $t\mapsto\epsilon$ to $\mathbb C[\epsilon]/(\epsilon^h)$ lifts to the incidence precisely for $h\le m$. At each of these orders there is exactly one lift. At order $m+1$ the same parameter prescription has no witness. Thus even at a smooth cubic with no projective automorphisms an arbitrarily long sequence of compatible marked infinitesimal parameters can stop at a prescribed order. The integer bound in Theorem~\ref{ex:line} concerns the specified family. It gives no bound for arbitrary lines in an ambient tensor space.

\begin{example}
Take $p=t^2$. In the basis $1,T$ of the dual numbers the three matrices are
\[
 D=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 C=\begin{pmatrix}0&0\\1&0\end{pmatrix},\qquad
 Q(t)=\begin{pmatrix}-1&t\\t&0\end{pmatrix}.
\]
Here $N=16$ and $R=19$. At zero the local component of the shortest scheme has length three. The other sixteen points are simple. At nonzero $t$ the local component has length four. The affine intersection has length two, although its only geometric parameter has a unique embedded witness. Compare Example~\ref{pe:double}, which uses the same polynomial but changes the rank by two off the section.
\end{example}

\subsection{An isolated intersection of exponential length}

Taking a single high power on a line costs dimension in the preceding construction. Allowing more directions presents the same local algebra by quadrics. We keep track of the resulting size to separate the order of a line contact from the length of a higher-dimensional section.

\begin{theorem}\label{ex:long}
For each $k\ge1$ there is an affine $k$-plane of concise cubics in $N=12k+12$ variables whose two border-rank sections at threshold $R=14k+14$ are both isomorphic to
\[
 \operatorname{Spec}\mathbb C[u]/(u^{2^k}).
\]
Their single support parameter gives a smooth hypersurface. In each model the length-$R$ spanning functor has this same local ring. The ambient parameter plane is injective modulo the independent-slot action, also on tangent vectors.
\end{theorem}
\begin{proof}
Use the $k$ equations
\[
 t_1^2-t_2,\quad t_2^2-t_3,\quad\ldots,\quad
 t_{k-1}^2-t_k,\quad t_k^2 .
\]
Successively substituting $t_i=u^{2^{i-1}}$ exhibits the stated ring, with inverse induced by $u\mapsto t_1$. A particularly small pencil is
\[
 L(t)=\begin{pmatrix}
 I_k&\operatorname{diag}(t_1,\ldots,t_k)\\
 -t_1\ \cdots\ -t_k&-t_2\ \cdots\ -t_k\ \ 0
 \end{pmatrix},
\]
where the lower right row is zero for $k=1$. Its Schur complement is exactly the displayed row of equations. The pencil retains all coordinates. Thus $b=k$, the symmetric matrix has order $3k+1$, and the formulas in \eqref{pe:size} give $N$ and $R$ as claimed. Apply Theorem~\ref{ap:functor}, Lemma~\ref{geo:infty} and Corollary~\ref{orb:transverse}.
\end{proof}

There is a reduced variant with the same format. Replace $t_k^2$ by $t_k^2-1$, changing only the final entry of the lower right row. The coordinate ring is $\mathbb C[u]/(u^{2^k}-1)$, with $2^k$ distinct complex points. All corresponding cubics may be made smooth simultaneously. A common choice of weights works for both examples, since there are finitely many parameters to check.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[ink,->] (-2.2,0)--(2.2,0);
\draw[ink,->] (0,-.42)--(0,2.18);
\draw[sea,thick,domain=-1.55:1.55,samples=60] plot (\x,{.8*\x*\x});
\draw[ink,very thick] (-1.85,0)--(1.85,0);
\fill[ink] (0,0) circle (2.7pt);
\node[font=\small,above] at (0,2.3) {$v=u^2,\quad v^2=0$};
\node[font=\small] at (0,-.75) {One point of length four};
\begin{scope}[xshift=6.5cm]
\draw[ink,->] (-2.2,.75)--(2.2,.75);
\draw[ink,->] (0,-1.0)--(0,2.46);
\draw[sea,thick] (0,.75) circle (1.3);
\foreach \x/\y in {0/1.3,0/-1.3,1.3/0,-1.3/0}{\fill[ink] (\x,{.75+\y}) circle (2.7pt);}
\node[font=\small,above] at (0,2.55) {$u^4=1$};
\node[font=\small] at (0,-1.25) {Four reduced points};
\end{scope}
\end{tikzpicture}
\caption{Two sections for $k=2$. On the left the horizontal line is doubled by its equation. On the right the four parameters are shown in the complex $u$-plane after eliminating $v$.}
\end{figure}

\subsection{The cost of asking for some member}

Consider affine pencils of complex cubics specified by rational coefficient arrays. One can ask whether there exists a complex parameter whose cubic has border rank at most the supplied threshold. Allow either the ordinary or symmetric model. The distinction between this problem and a single-tensor membership test is substantial even on our examples.

\begin{proposition}\label{ex:hard}
Feasibility of systems of integer polynomial equations given by arithmetic circuits reduces in deterministic polynomial time to the existence of a member of such a pencil with border rank at most $R$. The same construction works for the existence of a spanning scheme of length $R$ in either model. All members are concise and normal, with trivial projective stabilizer for the product action, and both ranks take values in $\{R,R+2\}$. In particular all four existence tests are NP-hard.
\end{proposition}

\begin{proof}
Use the gate presentation after \eqref{pe:size}. Its equations use polynomially many terms of degree at most two and coefficients of polynomial bit length. By the path construction a separate internal vertex for each degree-two term suffices. The extra identity blocks and the symmetric doubling have polynomial size. Choose the centered basis and the weights $4^\nu$ of Lemma~\ref{geo:infty}, without needing to prescribe a smooth fibre. Each weight uses $O(N)$ bits. The centered change of basis requires only the identity $z=\sum_h e_h/n$ and $w_i=e_i-z$ for $i<n$. Expansion of the cubic uses polynomially many arithmetic operations of bounded product depth on the coefficients of the pencil and these rational constants. The dense list of the constant array and all linear coefficient arrays has polynomial length. If desired a common denominator can be cleared by scaling the family by one nonzero integer.

The two existence equivalences now follow from Proposition~\ref{ap:equations} and Theorem~\ref{ap:functor}. For NP-hardness restrict to Boolean satisfiability in conjunctive normal form with three literals per clause \cite{exKarp}. Impose $x_i(x_i-1)=0$ for each variable. For a clause with literal values $l_1,l_2,l_3$ given by $x_i$ or $1-x_i$, impose $(1-l_1)(1-l_2)(1-l_3)=0$. The complex solutions are precisely the satisfying assignments before the gate variables are added, and each has one extension.
\end{proof}

In this Boolean example the initial scheme is actually reduced. The Boolean equations split the coordinate ring into one copy of $\mathbb C$ per assignment by the Chinese remainder theorem, and the clause equations discard the factors on which they are nonzero. Thus the number of complex parameters meeting the threshold equals the number of satisfying assignments. Each such parameter has exactly one embedded spanning scheme of the stated degree. This counts parameter values and embedded schemes, and does not count orderings, labels or limiting expressions.

When the parameter is given together with the defining matrix pencil, the rank formula needs just one matrix rank. The reduction in Proposition~\ref{ex:hard} supplies no method for eliminating the parameter while preserving a test on a single cubic. It would be incorrect to infer pointwise hardness of complex cubic border rank from it.

\section{Comparison with earlier results}\label{lit:first}

\subsection{Sections, singularities and witnesses}

There are several meanings of universality in the literature. Vakil's formulation of Murphy's law concerns singularity types on moduli spaces \cite{liVak}. Jelisiejew obtains universality up to retraction for the Hilbert scheme of points \cite{liJ}. Our construction fixes a closed immersion $X\hookrightarrow\mathbb A^q$ and recovers its defining ideal in that affine space. It says nothing by itself about which singularities occur on the ambient secant cone before taking the linear section.

For example, a smooth parabola can meet a line in a double point. Thus the existence of the nonreduced sections in Theorem~\ref{ex:line} does not show that their support points are singular on the ambient secant. Conversely an assertion that complicated singularities occur somewhere on a variety would not prescribe the defining ideal on a given affine parameter space. There are also two distinct smoothness questions in the present paper. A smooth member means that its cubic equation cuts out a smooth projective hypersurface. The smoothability of the finite local scheme is established separately in Theorem~\ref{co:smoothing}.

A further issue is what a construction retains of the space of witnesses. In Theorem~\ref{ap:functor} the inverse image of a secant and the functor assigning all embedded degree-$R$ spanning schemes agree. Recovering the former alone would not tell us whether the second map has several points or nontrivial infinitesimal fibres. The globally constant abstract algebra in \eqref{ap:product} makes this distinction concrete. The parameter equations can be arbitrarily complicated while the isomorphism class of the finite algebra stays fixed.

\subsection{Catalecticants, exterior flattenings and relative spans}

Determinantal descriptions of secants and the relevance of finite Gorenstein schemes in sufficiently positive embeddings are developed by Buczy\'nski, Ginensky and Landsberg \cite{liBGL} and by Buczy\'nska and Buczy\'nski \cite{liHigh}. Buczy\'nski and Jelisiejew \cite{liBJ} give a treatment of finite schemes and secants over arbitrary characteristic. The relative theory in Buczy\'nski and Keneshlou \cite{ri:BC} addresses scheme structure and families of spans. For related distinctions between secant and cactus varieties see Ga{\l}\k{a}zka, Ma\'ndziuk and Rupniewski \cite{liGMR}, and for a Grassmann version involving socle dimension see \cite{liGrass}.

The positive degree in the classical high-embedding results can grow with the length of the finite schemes. Here the embedding on the symmetric side is cubic, while the length is unbounded. We obtain equations on a selected affine family. We do not give generators for every cubic secant ideal. In fact a one-versus-two flattening of a concise cubic on $N$ variables has exactly $N$ independent rows. It cannot distinguish the two ranks $N+2+2b$ and $N+4+2b$. A projected exterior flattening has $3N$ rows, and the image of a single product has dimension at most two. The specialization in \eqref{eq:normal} uses these extra rows without introducing a variable change of basis in the ambient tensor space.

The exterior and vector bundle methods of Landsberg and Ottaviani \cite{eqBundle,eqLO} provide the framework for this calculation. Dole\v{z}\'alek and Micha{\l}ek \cite{eqDM} construct more general nonlinear equations extending beyond the cactus setting. Our method needs a linear flattening that bounds actual spans of finite schemes. If it failed to give such a bound, its rank on the tensor would provide no reason for a competing finite scheme to satisfy the equations used in Section~\ref{ri:aug}.

An image condition on a summand is familiar in decomposition algorithms \cite{ri:OO,ri:K}. Here the step from a condition on points to an equation in the coordinate algebra depends on two extra arguments. We augment the matrix over the base ring before specializing the projection, and we obtain the perfect multiplication pairing from minimality. Both arguments are needed when the point has tangent directions or when the parameter varies over a nonreduced ring.

\subsection{Uniqueness and border decompositions}

Uniqueness results for low ranks relative to the degree include the work of Ballico and Bernardi \cite{liBal}. In our setting rank grows with dimension. The leading part of the cubic is related to the Coppersmith--Winograd tensor \cite{coCW,coBL}. Its actual symmetric rank can also be understood from the theory of reducible cubics \cite{coCGV}. The extra powers change the geometry. A priori, a shortest expression by schemes could mix the added points with the core or move the three projections independently. The local computation after \eqref{ri:wedge} excludes both phenomena.

The multigraded approach to border apolarity of Buczy\'nska and Buczy\'nski \cite{liAp}, developed further by Ma\'ndziuk and Ventura \cite{liMV}, studies decompositions through ideals with prescribed Hilbert functions. The distinction between the span of a limit and the limit of spans is especially visible in the work of Huang, Micha{\l}ek and Ventura \cite{liHMV}. An ideal in a multigraded Hilbert scheme can contain information beyond the embedded finite scheme defined by its saturation. We make no identification of the entire border variety of sums of powers with a point. Our uniqueness theorem concerns actual finite spanning schemes, and Theorem~\ref{ar:main} additionally controls flat closures of shortest marked expressions under the stated pole bound.

\subsection{Comparing the two ranks and the two group actions}

Comon, Golub, Lim and Mourrain \cite{liCom} distinguish symmetric decompositions and ordinary tensor decompositions. Shitov's counterexample \cite{liCounter} concerns actual rank. For comparisons in low dimension see Seigal \cite{liSe}, and for equality of border ranks on classes of concise tensors of minimal border rank see Ma\'ndziuk and Ventura \cite{liMC}. Our cubic tensors have ordinary border rank strictly larger than the dimension of a factor. Equality with symmetric border rank here is proved by matching an ordinary lower bound and a symmetric construction. We do not deduce equality of the two actual ranks from the agreement of their strict lower bounds.

Isomorphism under changes of tensor coordinates and equivalence of cubic forms have been compared by reductions, for example in Grochow and Qiao \cite{liGQ}. Poonen \cite{liP} constructs hypersurfaces without extra automorphisms. Theorem~\ref{orb:main} is a statement about a particular affine family with a prescribed secant section. It separates all members under the larger product of three projective groups. Its proof also deals with the infinitesimal equivalence relation. Distinct weights alone would not force this conclusion. A diagonal cubic admits permutations compensated by rescaling individual coordinates. The trace section of the nonreduced component rules out exactly those rescalings.

\subsection{Comparison with earlier tensor universality constructions}

The connection between matrix completion and tensor rank occurs in Derksen \cite{liDer}. Schaefer and \v Stefankovi\v c \cite{liSS} and Shitov \cite{liSh} relate exact tensor rank to polynomial feasibility. The linearization used here shares the path construction behind determinantal representations \cite{peVal,peGK}. Its purpose is to preserve an ideal under matrix substitution, which is why the unit pivots and the inverse transformations are recorded.

Several earlier tensor results of the author are particularly close. We specify their relationship to the present construction.

\begin{enumerate}[leftmargin=2em]
\item The unit tensor orbit closure construction \cite{liUnit} already realizes affine schemes with their full ideals by linear sections of ordinary tensor border-rank loci. That construction can place the intersection in the smooth locus of the tensor variety and has a grouped-power assertion. Neither of those additional properties is needed here. Our smoothness assertion is about cubic hypersurfaces.
\item Five-slice universality \cite{liFive} treats the format $5\times r\times r$, with sharp results on defining degree and a circuit construction. A symmetric order-three tensor must instead have equal slot dimensions, and the same cubic here realizes the Veronese condition and the ordinary one. Our contact bound in Theorem~\ref{ex:line} is internal to the indicated matrix family. It is not a replacement for the extremal defining-degree theorem.
\item The smooth-cubic construction in \cite{liFinite} treats a complexity gap and the relation between matrix completion and symmetric forms. The present theorem recovers general affine schemes and a relative incidence. It imposes no binary alphabet condition.
\item The sparse Waring construction \cite{liWaring} includes unique minimum spanning schemes for its computational examples and permits independent slots. Its degree varies with the input. Here the degree remains three, and the parameter equations and the functor of witnesses are prescribed. The complexity assertion of Proposition~\ref{ex:hard} concerns existence on a pencil.
\end{enumerate}

In particular, several ingredients have independent precedents. The simultaneous conclusions use the four-letter enlargement, the rank chart on which the ordinary minors suffice, and the recovery of the local algebra over the base. None of the rank or incidence proofs requires a transfer of rigidity from a different tensor format.

\subsection{Open questions suggested by the construction}

The comparison at higher thresholds leaves a specific ideal-theoretic problem. On the full matrix space, is $\mathcal O_j=I_{j+1}(Q)$ also along rank $<j$? The possible kernel is killed by $I_j(Q)$ and has square zero. The minors of the particular exterior matrix generate precisely $I_j(Q)I_{j+1}(Q)$, which can be strictly smaller. An affirmative answer in general would therefore require additional equations or a different argument.

A second question concerns limiting schemes. Lemma~\ref{ar:localize} applies to every marked shortest degeneration. Does each isolated basis point necessarily occur without the pole assumption in Lemma~\ref{ar:extract}? If these points always occur with regular weights of the prescribed limiting values, the residual argument of Section~\ref{ar:first} would apply without any bound on the other weights. Finally, can the fixed choice of weights give a whole affine space of smooth cubics while retaining arbitrary scheme structure on its section? The common smooth hyperplane and the open cover of Corollary~\ref{geo:cover} leave this stronger requirement open.
\phantomsection

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\raggedright
\bibitem{liBal}
E.~Ballico and A.~Bernardi.
Unique decomposition for a polynomial of low rank.
\arx{1305.1219}.

\bibitem{coBL}
M.~Bl\"aser and V.~Lysikov.
On degeneration of tensors and algebras.
\emph{41st International Symposium on Mathematical Foundations of
Computer Science}, LIPIcs \textbf{58} (2016), article~19.
\href{https://doi.org/10.4230/LIPIcs.MFCS.2016.19}{Publisher record}.
\href{https://arxiv.org/abs/1606.04253}{arXiv:1606.04253}.

\bibitem{liHigh}
W.~Buczy\'nska and J.~Buczy\'nski.
Secant varieties to high degree Veronese reembeddings, catalecticant matrices and smoothable Gorenstein schemes.
\arx{1012.3563}.

\bibitem{liAp}
W.~Buczy\'nska and J.~Buczy\'nski.
Apolarity, border rank and multigraded Hilbert scheme.
\arx{1910.01944}.

\bibitem{liGrass}
W.~Buczy\'nska, J.~Buczy\'nski and M.~Ga{\l}\k{a}zka.
Grassmann cactus variety and socle dimension.
\arx{2507.21586}.

\bibitem{liBGL}
J.~Buczy\'nski, A.~Ginensky and J.~M.~Landsberg.
Determinantal equations for secant varieties and the Eisenbud--Koh--Stillman conjecture.
\arx{1007.0192}.

\bibitem{liBJ}
J.~Buczy\'nski and J.~Jelisiejew.
Finite schemes and secant varieties over arbitrary characteristic.
\arx{1703.02770}.

\bibitem{ri:BC}
J.~Buczy\'nski and H.~Keneshlou.
Cactus scheme, catalecticant minors, and scheme theoretic equations.
\href{https://arxiv.org/abs/2410.21908}{arXiv:2410.21908}.

\bibitem{coCGV}
E.~Carlini, C.~Guo and E.~Ventura.
Real and complex Waring rank of reducible cubic forms.
\href{https://doi.org/10.1016/j.jpaa.2016.05.007}{Publisher record}.
\href{https://arxiv.org/abs/1512.04905}{arXiv:1512.04905}.

\bibitem{liCom}
P.~Comon, G.~Golub, L.-H.~Lim and B.~Mourrain.
Symmetric tensors and symmetric tensor rank.
\arx{0802.1681}.

\bibitem{coCW}
D.~Coppersmith and S.~Winograd.
Matrix multiplication via arithmetic progressions.
\emph{Journal of Symbolic Computation} \textbf{9} (1990), 251--280.
\href{https://doi.org/10.1016/S0747-7171(08)80013-2}{Publisher record}.

\bibitem{eqDP}
C.~De Concini and C.~Procesi.
A characteristic free approach to invariant theory.
\emph{Advances in Mathematics} \textbf{21} (1976), 330--354.
\href{https://hdl.handle.net/11573/454044}{Bibliographic record}.

\bibitem{liDer}
H.~Derksen.
On the equivalence between low rank matrix completion and tensor rank.
\arx{1406.0080}.

\bibitem{eqDM}
M.~Dole\v{z}\'alek and M.~Micha{\l}ek.
Nonlinear methods for tensors: determinantal equations for secant varieties beyond cactus.
\href{https://arxiv.org/abs/2602.12762}{arXiv:2602.12762}.

\bibitem{geoCA}
D.~Eisenbud.
\emph{Commutative Algebra with a View Toward Algebraic Geometry}.
Graduate Texts in Mathematics 150, Springer, 1995.
\href{https://doi.org/10.1007/978-1-4612-5350-1}{Publisher record}.

\bibitem{liUnit}
D.~Ganz.
Defining degree and universal linear sections of the unit tensor orbit closure.
\href{https://hexagonmath.org/2612.02199v1}{Hexagon 2612.02199v1} (2026).

\bibitem{liFinite}
D.~Ganz.
Finite tests for computational universality, NP-hard border rank on smooth cubics and a universal five-manifold.
\href{https://hexagonmath.org/2612.05202v1}{Hexagon 2612.05202v1} (2026).

\bibitem{liFive}
D.~Ganz.
Five slices, sharp defining degree, and universal affine schemes in tensor border rank.
\href{https://hexagonmath.org/2612.05634v1}{Hexagon 2612.05634v1} (2026).

\bibitem{liWaring}
D.~Ganz.
PSPACE-hardness of complex border Waring rank for sparse polynomials.
\href{https://hexagonmath.org/2612.05809v1}{Hexagon 2612.05809v1} (2026).

\bibitem{liGMR}
M.~Ga{\l}\k{a}zka, T.~Ma\'ndziuk and F.~Rupniewski.
Distinguishing secant from cactus varieties.
\arx{2007.16203}.

\bibitem{peGK}
B.~Grenet, E.~Kaltofen, P.~Koiran and N.~Portier.
Symmetric determinantal representation of formulas and weakly skew circuits.
\arx{1007.3804}.

\bibitem{liGQ}
J.~A.~Grochow and Y.~Qiao.
Isomorphism problems for tensors, groups, and cubic forms: completeness and reductions.
\arx{1907.00309}.

\bibitem{liHMV}
H.~Huang, M.~Micha{\l}ek and E.~Ventura.
Vanishing Hessian, wild forms and their border VSP.
\arx{1912.13174}.

\bibitem{liJ}
J.~Jelisiejew.
Pathologies on the Hilbert scheme of points.
\arx{1812.08531}.

\bibitem{exKarp}
R.~M.~Karp.
Reducibility among combinatorial problems.
In \emph{Complexity of Computer Computations}, Plenum, 1972, 85--103.
\href{https://doi.org/10.1007/978-1-4684-2001-2_9}{Publisher record}.

\bibitem{ri:K}
P.~K.~Kothari, A.~Moitra and A.~S.~Wein.
Overcomplete tensor decomposition via Koszul--Young flattenings.
\href{https://arxiv.org/abs/2411.14344}{arXiv:2411.14344}.

\bibitem{eqLO}
J.~M.~Landsberg and G.~Ottaviani.
Equations for secant varieties of Veronese and other varieties.
\href{https://arxiv.org/abs/1111.4567}{arXiv:1111.4567}.

\bibitem{eqBundle}
J.~M.~Landsberg and G.~Ottaviani.
Equations for secant varieties via vector bundles.
\href{https://arxiv.org/abs/1010.1825}{arXiv:1010.1825}.

\bibitem{liMV}
T.~Ma\'ndziuk and E.~Ventura.
Border apolarity and varieties of sums of powers.
\arx{2310.19625}.

\bibitem{liMC}
T.~Ma\'ndziuk and E.~Ventura.
Symmetrization maps and minimal border rank Comon's conjecture.
\arx{2411.05721}.

\bibitem{ri:OO}
L.~Oeding and G.~Ottaviani.
Eigenvectors of tensors and algorithms for Waring decomposition.
\href{https://arxiv.org/abs/1103.0203}{arXiv:1103.0203}.

\bibitem{liP}
B.~Poonen.
Varieties without extra automorphisms III: Hypersurfaces.
\href{https://math.mit.edu/~poonen/papers/projaut.pdf}{Author's version}.

\bibitem{liSS}
M.~Schaefer and D.~\v Stefankovi\v c.
The complexity of tensor rank.
\arx{1612.04338}.

\bibitem{liSe}
A.~Seigal.
Ranks and symmetric ranks of cubic surfaces.
\arx{1801.05377}.

\bibitem{liSh}
Y.~Shitov.
How hard is the tensor rank?
\arx{1611.01559}.

\bibitem{liCounter}
Y.~Shitov.
A counterexample to Comon's conjecture.
\arx{1705.08740}.

\bibitem{eqSS}
J.~Sidman and S.~Sullivant.
Prolongations and computational algebra.
\href{https://arxiv.org/abs/math/0611696}{arXiv:math/0611696}.

\bibitem{liVak}
R.~Vakil.
Murphy's law in algebraic geometry: Badly-behaved deformation spaces.
\arx{math/0411469}.

\bibitem{peVal}
L.~G.~Valiant.
Completeness classes in algebra.
In \emph{Proceedings of the Eleventh Annual ACM Symposium on Theory of Computing}, 1979, 249--261.
\href{https://doi.org/10.1145/800135.804419}{Publisher record}.
\end{thebibliography}
\end{document}